\documentclass[11pt]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{xcolor}
\newcommand{\versiondate}{December 23, 2026}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Formal periods of t-motives: a Kontsevich-Zagier theorem in positive characteristic (Version 2.1)},
  pdfauthor={Dakota Charles Baker},
  pdfsubject={Version 2.1, \versiondate}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{introthm}{Theorem}
\newtheorem{introprop}{Proposition}
\newtheorem{introcor}{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\Fq}{\mathbb{F}_q}
\newcommand{\Fbar}{\overline{\mathbb{F}}_q}
\newcommand{\Ci}{\mathbb{C}_\infty}
\newcommand{\Cw}{\mathbb{C}_w}
\newcommand{\kbar}{\overline{k}}
\newcommand{\cG}{\mathcal{G}}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\cP}{\mathcal{P}}
\newcommand{\cD}{\mathcal{D}}
\newcommand{\cB}{\mathcal{B}}
\newcommand{\cI}{\mathcal{I}}
\newcommand{\cT}{\mathcal{T}}
\newcommand{\cZ}{\mathcal{Z}}
\newcommand{\cA}{\mathcal{A}}
\newcommand{\sC}{\mathscr{C}}
\newcommand{\sT}{\mathscr{T}}
\newcommand{\EE}{\mathbb{E}}
\newcommand{\TT}{\mathbb{T}}
\newcommand{\per}{\operatorname{per}}

\DeclareMathOperator{\trdeg}{trdeg}
\DeclareMathOperator{\Mat}{Mat}
\DeclareMathOperator{\Frac}{Frac}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\ord}{ord}

\DeclareMathOperator{\height}{ht}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\pp}{pp}

\title[Formal periods of $t$-motives]{Formal periods of $t$-motives:
a Kontsevich--Zagier theorem in positive characteristic}

\author{Dakota Charles Baker}
\email{dcb@dakotacharlesbaker.com}
\date{}
\newcommand{\versionline}{\begin{center}\small Version 2.1 (\versiondate).
Version 2.1 corrects and completes the wording of several proofs and adds,
after Lemma~\ref{lem:formal-relation}, a paragraph on the dependence among
the defining rules.  No statement changes, except that the certificate in
Theorem~\ref{thm:bounded} is now attached to each relation that the
algorithm outputs.
Version 2 (December 22, 2026)
writes out several arguments in full, adds exact locators and adds credits to
related work.
Lemma~\ref{lem:continuation} is restated: its first part is now stated on the
parameter slice used by the incidence formula, since the earlier form fails at
some non-generic points, and its second part at generic points, the only ones
used, over a field that also contains the coefficients of the equations of the
parameter variety and an element whose absolute value is the radius.
Theorem~\ref{thm:period-base} now also states the case of an infinite
tower, which Corollary~\ref{icor:tower} uses.
In the introduction, Theorem~\ref{ithm:presentation} now uses the term of
Definition~\ref{def:presentation}, and Theorem~\ref{ithm:algorithms}
states its second algorithm, as Theorem~\ref{thm:support} does, for Betti
vectors of regular modules over~$\kbar$.  No other theorem, proposition
or corollary changes.
\end{center}}


\begin{document}

\begin{abstract}
Let $k=\Fq(\theta)$, let $w$ be a place of $k$, and let $\Cw$ be the
completion of an algebraic closure of the completion $k_w$.  For Frobenius
difference modules over $K(t)$ that are regular along the backward
Frobenius orbit $\theta^{1/q^i}$ of the characteristic point, where $K$ is
an algebraically closed subfield of $\Cw$ containing $\kbar$, we define an
algebra of formal periods by additivity, functoriality and a
Frobenius--Stokes rule, together with an evaluation map to $\Cw$.  We show
that the formal periods of each finite family of solutions form a
geometrically integral algebra of dimension equal to the transcendence
degree of the solutions, that the observed point is a smooth point of it,
and that adjoining further solutions never collapses it.  For rigid
analytically trivial dual $t$-motives over $\kbar$ at the infinite place,
injectivity of the evaluation map is a reformulation of the criterion of
Anderson, Brownawell and Papanikolas, and we record it as such.  Over a
transcendental base the unchanged statement fails, as it does for
$\mathbb{G}_m$ over $\overline{\mathbb{Q}(\pi)}$.  We prove a corrected form:
if $K$ has transcendence degree $d$ over $\kbar$, there are $h\le d$ formal
elements from which every relation among the periods of all modules over
$K$ follows, up to radical and localization at elements of nonzero value;
for coefficient fields generated by completion-independent towers, no
additional equation is needed.  At every place, the evaluation map is
injective for all regular modules with algebraic coefficients.  These
proofs use the Frobenius incidence formula and its version at every place.
Finally we give algorithms for the rational solutions of Frobenius
equations and for all period relations of bounded degree.
\end{abstract}

\maketitle
\versionline

\section{Introduction}
\label{sec:intro}

\subsection{Formal periods}

Kontsevich and Zagier \cite[\S1.2, Conjecture~1]{KZ01} proposed that every algebraic relation
among periods over $\overline{\mathbb{Q}}$ follows from three rules:
additivity, change of variables, and Stokes's formula.  In Nori's
formulation, as presented by Huber and M\"uller-Stach \cite{HMS17}, the algebra of formal periods is the
coordinate ring of the torsor of tensor isomorphisms between the Betti and
de~Rham realizations \cite[Theorem~31]{Ayo14}, \cite[Proposition~4.11]{Hub20},
and the conjecture says that the period point of this torsor is generic
\cite[Proposition~29 and Corollary~32]{Ayo14}; see also André
\cite[\S7.5 and Chapter~23]{And04}.
The base field matters \cite[Remark~15]{Ayo14}.  Over
$K=\overline{\mathbb{Q}(\pi)}$ the formal period $Z$ of $\mathbb{G}_m$
satisfies the numerical relation $Z-2\pi i=0$, which no rule produces.
Indeed, let $M$ be the motive of $\mathbb{G}_m$ relative to $\{1\}$.  In Nori's
formulation the formal periods of $M$ form the coordinate ring of the torsor
$X(M)$ of the Tannakian category $\langle M\rangle$ that $M$ generates
\cite[Proposition~4.11]{Hub20}, \cite[Lemma~27]{Ayo14}, and this ring is a
subring of the algebra of all formal periods, because $\langle M\rangle$ is
closed under subquotients \cite[Proposition~5.2]{Hub20}.  The Tannakian group
of $\langle M\rangle$ is a closed subgroup of $\GL(H_B(M))=\mathbb{G}_m$
containing the Mumford--Tate group $\mathbb{G}_m$ of the Hodge realization
$\mathbb{Q}(-1)$, so it is $\mathbb{G}_m$, and $X(M)$ is the whole
$\mathbb{G}_m$-torsor $\operatorname{Isom}_K(H_{\mathrm{dR}}(M),H_B(M)\otimes K)$,
with coordinate ring $K[Z,Z^{-1}]$, in which $Z-2\pi i\neq0$ although
$2\pi i\in K$.
André's generalized period conjecture \cite[\S23.4]{And04} (see
\cite[Remark~24]{Ayo14}) and Ayoub's relative version
\cite[Th\'eor\`eme~1.8 and Remarque~1.9]{Ayo15} account for the transcendence
of the base.

In positive characteristic the analogous transcendence theory is much
further advanced.  Anderson, Brownawell and Papanikolas \cite[Theorem~3.1.1]{ABP04} proved
a linear independence criterion for special values of solutions of
Frobenius difference equations, and Papanikolas \cite[Theorem~1.1.7]{Pap08} proved that the
transcendence degree of the periods of a rigid analytically trivial dual
$t$-motive equals the dimension of its difference Galois group.  These
results have been developed by Chang and Papanikolas \cite{CP12}, Chang,
Papanikolas and Yu \cite{CPY}, Maurischat \cite{Mau22}, Namoijam
\cite{Nam25} and others; Hartl and Juschka \cite{HJ20} survey the theory of
$t$-motives and their realizations.  At finite places Chen \cite[Theorem~2.2.2]{Che23}
proved a $v$-adic criterion of the same kind, used by Matsuzuki
\cite[Theorem~4.4]{Mat26}.  In concurrent work, Gezmi\c{s} and Green \cite[\S1.1 and Remark~1.12]{GG26} refer
to periods of Kontsevich--Zagier type in Anderson's setting.

This paper sets up formal periods for Frobenius difference modules over an
arbitrary algebraically closed coefficient field $K$, at an arbitrary place
of $k=\Fq(\theta)$, and asks which relations among the numerical periods are
formal.

\subsection{Setting}
\label{subsec:intro-setting}

Let $\Fq$ be a finite field of characteristic $p$, let $k=\Fq(\theta)$, let
$w$ be a place of $k$ (the infinite place $\infty$ or a finite place), and
let $\Cw$ be the completion of an algebraic closure of $k_w$.  Let $K$ be an
algebraically closed subfield of $\Cw$ containing the algebraic closure
$\kbar$ of $k$ in $\Cw$.  Let $t$ be an independent variable, and let
$\tau$ act on $\Cw(t)$ by raising coefficients to the $q$-th power and fixing
$t$.  Put $a_i=\theta^{1/q^i}$ for $i\ge0$.

A \emph{regular Frobenius module} over $K$ of rank $r$ is a matrix
$B\in\GL_r(K(t))$ such that $B$ and $B^{-1}$ have no pole at any $a_i$,
$i\ge0$; a morphism $B_V\to B_W$ is a rational matrix $H$ with
$HB_V=B_W\,\tau(H)$.  Its \emph{Betti vectors} are the solutions
$\gamma=B\,\tau\gamma$ in the completion $\cG$ of $\Cw(t)$ for the Gauss norm,
and its \emph{de~Rham covectors} are the elements of $(K^r)^\vee$.  A dual
$t$-motive with $\Psi^{(-1)}=\Phi\Psi$ gives the regular module
$B=\tau(\Phi)$, and the columns of $\Psi$ are Betti vectors.  Every Betti
vector $\gamma$ has a value $\per_w(\gamma)\in\Cw^r$ at the characteristic
point, defined by Frobenius continuation along the backward orbit
(Section~\ref{sec:evaluation}); for entire solutions at $\infty$ it is the
ordinary value at $t=\theta$ (Lemma~\ref{lem:entire}).  The algebra $\cP_K(\sC,w)$ of formal periods
of a tensor category $\sC$ of such modules is generated by symbols
$[V,\omega,\gamma]$ subject to additivity and products, functoriality
under morphisms, and a Frobenius--Stokes rule
(Definition~\ref{def:formal}); evaluation
$[V,\omega,\gamma]\mapsto\omega(\per_w(\gamma))$ defines
$\per_w\colon\cP_K(\sC,w)\to\Cw$.

\subsection{Results}

The structural input is the following.

\begin{introthm}[Proposition~\ref{prop:structure} and
Theorem~\ref{thm:colimit}]
\label{ithm:structure}
For a finite family $g$ of Betti vectors of regular Frobenius modules over
$K$, the subalgebra of $\cP_K$ generated by the coordinates of $g$ is a
geometrically integral $K$-algebra of dimension
$\trdeg_{\Cw(t)}\Cw(t)(g)$; it is the quotient of $K[Z]$ by the
specialization at $t=\theta$ of the ideal of functional relations of $g$
with coefficients regular at $\theta$; the point $\per_w(g)$ is a smooth
point of it; and $\cP_K$ is the directed union of these algebras, with
injective transition maps.  In particular $\cP_K$ is a domain.
\end{introthm}

For dual $t$-motives over $\kbar$ at $\infty$, injectivity of $\per_\infty$
is a reformulation of the criterion of Anderson, Brownawell and
Papanikolas, and we present it as such.

\begin{introprop}[Proposition~\ref{prop:ABP}; a reformulation of
{\cite[Theorem~3.1.1]{ABP04}}]
\label{iprop:ABP}
Let $\sT$ be the class of regular Frobenius modules generated, with direct
sums, tensor products, duals and subquotients, by the dual $t$-motives $\Phi\in\Mat_r(\kbar[t])$ with
$\det\Phi=c(t-\theta)^s$ that admit $\Psi\in\GL_r(\TT)$ with
$\Psi^{(-1)}=\Phi\Psi$, where $\TT$ is the Tate algebra of the closed unit
disc.  Then $\per_\infty\colon\cP_{\kbar}(\sT,\infty)\to\Ci$ is injective.
\end{introprop}

Over a transcendental base the unchanged statement fails, by the expected
obstruction.

\begin{introprop}[Proposition~\ref{thm:carlitz}]
\label{ithm:carlitz}
Let $\Omega$ be the Anderson--Thakur function of the Carlitz motive,
$u=\Omega(\theta)$, and let $K$ be the algebraic closure of $\kbar(u)$ in
$\Ci$.  Then the formal period $Z$ of the Carlitz motive satisfies
$Z-u\neq0$ in $\cP_K$ and $\per_\infty(Z-u)=0$.  The same holds for the
module $u^{q-1}(t-\theta^q)$, whose coefficients generate $K$
algebraically over $\kbar$ and whose formal period has value~$1$.
\end{introprop}

The corrected statement attaches the missing information to the embedding
of the coefficient field, and it is finite.

\begin{introthm}[Theorems~\ref{thm:presentation-length}
and~\ref{thm:presentation}]
\label{ithm:presentation}
Let $K\subset\Cw$ be algebraically closed, contain $\kbar$, and have finite
transcendence degree $d$ over $\kbar$, and let $\cP_K$ be the formal-period
algebra of all regular Frobenius modules over $K$ at $w$.  There are an
integer $h\le d$ and elements $\hat f_1,\dots,\hat f_h\in\cP_K$ such that
\[
  \ker(\per_w)=\cP_K\cap\sqrt{(\hat f_1,\dots,\hat f_h)\,\cP_K[\mathcal M^{-1}]},
  \qquad \mathcal M=\{s\in\cP_K:\per_w(s)\ne0\}.
\]
Equivalently, for every $R\in\cP_K$ with $\per_w(R)=0$ there are $m\ge1$,
$s$ with $\per_w(s)\neq0$, and $A_i\in\cP_K$ with
$sR^m=\sum_{i\le h}A_i\hat f_i$.  The integer $h$ is the largest height of
the kernel of $\per_w$ on a finite family, and the $\hat f_i$ may be taken
to be the formal equations of any coefficient presentation
(Definition~\ref{def:presentation}) of maximal length.
\end{introthm}

Both the radical and the localization are necessary
(Remark~\ref{rem:radical}).  For explicit bases the equations are known in
advance.

\begin{introcor}[Corollary~\ref{cor:tower}, Lemma~\ref{lem:explicit-towers}
and Theorem~\ref{thm:period-base}]
\label{icor:tower}
If $K$ is the algebraic closure in $\Cw$ of $\kbar(u_1,\dots,u_d)$, where
each $u_i$ is transcendental over the closure of $k_w(u_1,\dots,u_{i-1})$ in
$\Cw$, then $\per_w$ is injective on $\cP_K$.  This holds for
$K=\overline{\kbar(u)}$ whenever $u$ is transcendental over $k_w$, and such
towers of every length, finite or infinite, exist.  If $K$ is generated by
algebraically independent periods $y_1,\dots,y_h$ of modules over $\kbar$
and such a tower, every relation follows from the formal rules and the $h$
assignments $Y_i=y_i$, up to radical and localization as above.
\end{introcor}

For the Carlitz example of Proposition~\ref{ithm:carlitz}, the single
assignment $Z=\Omega(\theta)$ repairs the statement for all modules over $K$
(Example~\ref{ex:carlitz-repaired}).  At every place, algebraic coefficients
suffice.

\begin{introthm}[Theorem~\ref{thm:algebraic}]
\label{ithm:algebraic}
For every place $w$ of $k$, the evaluation map
$\per_w\colon\cP_{\kbar}\to\Cw$ on the formal periods of all regular
Frobenius modules over $\kbar$ is injective.
\end{introthm}

At a finite place this applies to all Betti vectors in the Gauss
completion, with no hypothesis that they form a full basis of solutions.
Finally the relations can be computed.

\begin{introthm}[Theorems~\ref{thm:rational-sections},
\ref{thm:support} and~\ref{thm:bounded}]
\label{ithm:algorithms}
Given exact algebraic data, there are algorithms that compute an
$\Fq(t)$-basis of the rational solutions of $x=C\,\tau x$ for
$C\in\GL_n(\kbar(t))$; the least rational Frobenius-stable subspace
containing a given Betti vector of a regular module over $\kbar$; and, for a finite family of Betti vectors
of modules over $\kbar$ and an integer $d$, a $\kbar$-basis of all
polynomial relations of degree at most $d$ among their periods, each with a
Frobenius-stable subobject certificate.
\end{introthm}

\subsection{What is new}
\label{subsec:new}

Proposition~\ref{iprop:ABP} is not a new transcendence result.  Its
arithmetic inputs are \cite[Proposition~3.1.3 and Theorem~3.1.1]{ABP04},
applied to tensor powers as in \cite[proof of Theorem~5.2.2]{Pap08}, and it
does not use Papanikolas's theorem.  What it adds is the observation that the three rules
are complete for these motives.  Proposition~\ref{ithm:carlitz} is the
function-field form of the obstruction recalled above for $\mathbb{G}_m$ over
$\overline{\mathbb{Q}(\pi)}$.

The results we regard as the content of the paper are
Theorem~\ref{ithm:structure}, which holds for arbitrary families of Gauss
solutions at an arbitrary place and over an arbitrary algebraically closed
base, with no full matrix of solutions and no semisimplicity; the finite
presentation of Theorem~\ref{ithm:presentation} and the explicit bases of
Corollary~\ref{icor:tower}; Theorem~\ref{ithm:algebraic} at the finite
places; and the algorithms of Theorem~\ref{ithm:algorithms}.

At a finite place, for entire solutions of polynomial systems with
algebraic coefficients, Chen's $v$-adic criterion
\cite[Theorem~2.2.2]{Che23} is the arithmetic input of the same kind as
\cite[Theorem~3.1.1]{ABP04} at $\infty$, and in that scope the isolated case
of the incidence formula used here is Matsuzuki's $v$-adic form of
Papanikolas's equality \cite[Theorem~4.4]{Mat26}, deduced from Chen's
criterion.  Earlier, Mishiba \cite[Theorem~1.1]{Mis12} proved a $v$-adic analogue of
\cite[Theorems~4.3.1 and~4.5.10]{Pap08}, at the level of functions, for the
field generated by the $v$-adic periods of a $t$-motive (with $v$ a place of
the variable $t$), and a $v$-adic criterion of
Anderson--Brownawell--Papanikolas type in rank one \cite[\S6]{Mis12}.
For a finite place $w$ of $k$, Chang, Wei and Yu
\cite[Theorem~1.4.1]{CWY25} prove that every $\kbar$-algebraic relation
among the $w$-adic arithmetic gamma values at rational $p$-adic integers
follows from their functional equations, the standard monomial relations
and Thakur's analogue of the Gross--Koblitz formula.  They express these values through
$w$-adic crystalline--de~Rham periods of Carlitz motives with complex
multiplication, and prove the needed algebraic independence by exchanging
the roles of $w$ and the infinite place and applying
Papanikolas's theorem \cite[\S5]{CWY25}.  Their theorem gives the
transcendence degree of one family of values;
Theorem~\ref{ithm:algebraic} identifies the relations among the periods of
all regular modules over $\kbar$ with the formal ones and computes the
transcendence degree of no particular family, and neither result is deduced
from the other.

Polynomial solutions of particular Frobenius difference equations have been
used algorithmically before.  Chang, Papanikolas and Yu
\cite[Theorem~2.5.2 and \S3.1]{CPY19} express linear relations
among special values through the triviality of extensions of Frobenius
modules, that is, through polynomial solutions of a Frobenius difference
equation, and give an algorithm that decides whether a multizeta value is
Eulerian \cite[Theorem~6.1.1 and \S6.1.1]{CPY19}.  Chen, Huang and Namoijam
\cite[Theorems~1.1.3 and~1.2.1]{CHN26} identify the $\Fq[t]$-linear
relations among finitely many points of a $t$-module over a global function
field with the polynomial solutions of an associated inhomogeneous Frobenius
difference equation, and compute them.  Theorem~\ref{ithm:algorithms}
concerns the rational solutions of an arbitrary system $x=C\,\tau x$ with
$C\in\GL_n(\kbar(t))$ and the polynomial relations of bounded degree among
periods; neither it nor these results contains the other.
As far as we know, the results named above as the content of the paper are
new.

The proofs of Theorems~\ref{ithm:presentation} and~\ref{ithm:algebraic} and
of Corollary~\ref{icor:tower} use the Frobenius incidence formula of the
companion paper, recalled as Theorem~\ref{thm:incidence}: Theorem~A of
\cite{FGT} at the infinite place and Theorem~B of \cite{FGT} at the finite
places.  Theorem~\ref{ithm:structure},
Propositions~\ref{iprop:ABP} and~\ref{ithm:carlitz} and the algorithms
for rational solutions and supports do not use them.

\subsection{Organization}

Section~\ref{sec:modules} sets up regular Frobenius modules and their Betti
vectors, and Section~\ref{sec:formal-def} the formal periods.
Section~\ref{sec:evaluation} constructs the evaluation.
Section~\ref{sec:structure} proves Theorem~\ref{ithm:structure}.
Section~\ref{sec:ABP} treats dual $t$-motives over $\kbar$ and the Carlitz
example.  Section~\ref{sec:incidence} recalls the incidence formula and
proves Theorem~\ref{ithm:algebraic}.  Sections~\ref{sec:relative}
and~\ref{sec:towers} treat transcendental bases, and
Section~\ref{sec:algorithms} the algorithms.

\section{Regular Frobenius modules}
\label{sec:modules}

\subsection{The Gauss field}
\label{subsec:gauss}

Throughout, $w$ is a place of $k=\Fq(\theta)$, $|\cdot|$ is an absolute value
of $\Cw$ extending that of $k_w$, and $K\subset\Cw$ is an algebraically closed
field containing $\kbar$.  Since $\theta$ is transcendental over $\Fq$, the
points $a_i=\theta^{1/q^i}\in\kbar$ $(i\ge0)$ are pairwise distinct.  Put
\[
  E=K(t),\qquad F=\Fq(t),\qquad \cO_i=K[t]_{(t-a_i)}\quad(i\ge0).
\]
The Gauss norm of $f=\sum_jc_jt^j\in\Cw[t]$ is $\|f\|=\max_j|c_j|$; it is
multiplicative and extends to $\Cw(t)$.  Let $\cG$ be the completion of
$\Cw(t)$ for it; its residue field is $\Fbar(t)$.  The map $\tau$, which
raises the coefficients of a rational function to the $q$-th power and fixes
$t$, satisfies $\|\tau f\|=\|f\|^q$; since $\Cw$ is perfect it is an
automorphism of $\Cw(t)$, and it extends to a continuous automorphism of
$\cG$.  It maps $E$ onto $E$, because $K$ is perfect, and
$\tau(t-a_{i+1})=t-a_i$, so $\tau(\cO_{i+1})=\cO_i$.  For vectors and
matrices, $\|\cdot\|$ is the maximum of the norms of the entries, and $\tau$
acts entrywise.

\begin{lemma}\label{lem:fixed}
The fixed field of $\tau$ in $\cG$ is $F=\Fq(t)$.
\end{lemma}

\begin{proof}
Clearly $F$ is fixed.  If $f\in\cG$ is fixed and nonzero, then
$\|f\|=\|f\|^q$, so $\|f\|=1$.  Its residue $\bar f\in\Fbar(t)$ is fixed by
the coefficient Frobenius, hence lies in $\Fq(t)$, the fixed field of
$\operatorname{Gal}(\Fbar/\Fq)$ acting on coefficients.  Choose $r\in\Fq(t)$
with residue $\bar f$; then $\|r\|=1$ and $f-r$ is fixed with $\|f-r\|<1$,
so $f-r=0$.
\end{proof}

\begin{lemma}[threshold]\label{lem:threshold}
Let $D\in\GL_s(\Cw(t))$ and let $h\in\cG^s$ satisfy $h=D\,\tau h$.  If
$h\ne0$ then $\|h\|\ge\|D\|^{-1/(q-1)}$.
\end{lemma}

\begin{proof}
$\|h\|=\|D\,\tau h\|\le\|D\|\,\|h\|^q$, and $\|h\|>0$.
\end{proof}

\begin{lemma}\label{lem:independence}
Let $B\in\GL_r(\Cw(t))$.  Solutions $\gamma_1,\dots,\gamma_m\in\cG^r$ of
$\gamma=B\,\tau\gamma$ that are linearly independent over $F$ are linearly
independent over $\cG$.  In particular the solutions form an $F$-vector
space of dimension at most $r$.
\end{lemma}

\begin{proof}
Take a nontrivial relation $\sum_jc_j\gamma_j=0$ over $\cG$ with the fewest
nonzero coefficients, normalized so that $c_1=1$.  Applying $B\tau$ gives
$\sum_j\tau(c_j)\gamma_j=0$, and subtracting gives a shorter relation
$\sum_j(\tau(c_j)-c_j)\gamma_j=0$.  So $\tau(c_j)=c_j$ for all $j$, and
$c_j\in F$ by Lemma~\ref{lem:fixed}.
\end{proof}

\subsection{Modules and morphisms}

\begin{definition}\label{def:regular}
A \emph{regular Frobenius module} $V$ over $K$ of rank $r_V$ is a matrix
$B_V\in\GL_{r_V}(E)$ with $B_V,B_V^{-1}\in\Mat_{r_V}(\cO_i)$ for every
$i\ge0$.  A \emph{morphism} $H\colon V\to W$ is a matrix
$H\in\Mat_{r_W\times r_V}(E)$ with
\begin{equation}\label{eq:morphism}
  H\,B_V=B_W\,\tau(H).
\end{equation}
The \emph{Betti space} is $\cB_w(V)=\{\gamma\in\cG^{r_V}:\gamma=B_V\tau\gamma\}$,
an $F$-vector space of dimension at most $r_V$ (Lemma~\ref{lem:independence});
$V$ is \emph{full} if equality holds.  The \emph{de~Rham fibre} is
$\cD(V)=K^{r_V}$, and $\cD(H)=H(\theta)$.
\end{definition}

Direct sums are block diagonal; the tensor product is
$B_{V\otimes W}=B_V\otimes B_W$ (Kronecker product), with
$\cD(V\otimes W)=\cD(V)\otimes\cD(W)$ and Betti vectors $\gamma\otimes\delta$;
the dual is $B_{V^\vee}=(B_V^{\top})^{-1}$; the unit $\mathbf 1$ is the rank-one
module $B=1$.  All are regular.  If $\gamma\in\cB_w(V)$ then
$H\gamma\in\cB_w(W)$ for every morphism $H$, because
$B_W\tau(H\gamma)=B_W\tau(H)\tau\gamma=HB_V\tau\gamma=H\gamma$.  For
$b\in F$, multiplication by $b$ is a morphism $V\to V$.  The evaluation map
$\mathrm{ev}\colon V\otimes V^\vee\to\mathbf 1$, $x\otimes y\mapsto y^\top x$,
is a morphism, because $(B_V^{-\top}y)^\top(B_Vx)=y^\top x$.

\begin{lemma}\label{lem:morph-regular}
Every morphism $H\colon V\to W$ has entries in $\cO_i$ for every $i\ge0$, and
the rank of $H(a_i)$ equals the rank of $H$ over $E$.
\end{lemma}

\begin{proof}
For a nonzero rational matrix $M$ let $\nu_i(M)$ be the least order at $a_i$
of its entries.  By~\eqref{eq:morphism}, $H=B_W\tau(H)B_V^{-1}$ and
$\tau(H)=B_W^{-1}HB_V$, and $B_V^{\pm1},B_W^{\pm1}$ are invertible over
$\cO_i$, so $\nu_i(H)=\nu_i(\tau H)$.  Since $\tau(t-a_{i+1})=t-a_i$,
$\nu_i(\tau H)=\nu_{i+1}(H)$.  Hence $\nu_i(H)$ does not depend on $i$; a
pole at one $a_i$ would be a pole at infinitely many distinct points, which
is impossible for a rational matrix.  For the rank, let $\rho$ be the rank of
$H$ over $E$.  The exterior power $\bigwedge^\rho H$ is a nonzero morphism
$\bigwedge^\rho V\to\bigwedge^\rho W$, and the same argument shows that the
least order of its entries at $a_i$ does not depend on $i$; a positive value
would be a zero of the nonzero entries at infinitely many points.  So for
every $i$ some $\rho\times\rho$ minor of $H$ is nonzero at $a_i$.
\end{proof}

In particular $\cD$ is a faithful functor: $H(\theta)=0$ forces $H=0$.

\begin{lemma}[subobjects]\label{lem:subobject}
Let $U\subseteq E^r$ be a subspace with $B_V\tau(U)=U$.  There is
$P\in\GL_r(K[t])$ whose first $\dim U$ columns form a basis of the
$K[t]$-module $U\cap K[t]^r$, and for every such $P$
\begin{equation}\label{eq:block}
  P^{-1}B_V\,\tau(P)=\begin{pmatrix}B_U&*\\0&B_Q\end{pmatrix}
\end{equation}
with regular Frobenius modules $B_U$ and $B_Q$.  The first columns $P_U$ of
$P$ form a morphism $U\to V$, and the last rows $H_Q$ of $P^{-1}$ a morphism
$V\to Q$.
\end{lemma}

\begin{proof}
$U\cap K[t]^r$ is a saturated submodule of the free $K[t]$-module $K[t]^r$,
hence a direct summand since $K[t]$ is a principal ideal domain; a basis of
it extends to a basis of $K[t]^r$, the columns of $P$.  The matrix
$P^{-1}B_V\tau(P)$ maps the span of the first $\dim U$ standard vectors to
itself, because $B_V\tau(U)=U$ and $\tau(P)$ has the same first-column span
property for $\tau(U)$; so it is block upper triangular.  It lies in
$\GL_r(\cO_i)$ for every $i$, since $P^{\pm1}$ and $\tau(P)^{\pm1}$ are
polynomial; the diagonal blocks of a block-triangular invertible matrix over
the local ring $\cO_i$ are invertible over $\cO_i$.  Comparing the first
columns of $B_V\tau(P)=P\cdot(P^{-1}B_V\tau P)$ gives
$B_V\tau(P_U)=P_UB_U$, which is~\eqref{eq:morphism}; comparing the last rows
of $(P^{-1}B_V\tau P)\,\tau(P)^{-1}=P^{-1}B_V$ gives $B_Q\tau(H_Q)=H_QB_V$.
\end{proof}

The \emph{least rational support} of a vector $z\in\cG^r$ is
\[
  U_z=\{x\in E^r:\ \ell x=0\ \text{for every row }\ell\in E^{1\times r}
  \text{ with }\ell z=0\}.
\]

\begin{lemma}\label{lem:support}
$U_z$ is the least $E$-subspace $U\subseteq E^r$ with $z\in U\otimes_E\cG$.  If
$z=B\,\tau z$ for some $B\in\GL_r(E)$ then $B\tau(U_z)=U_z$.
\end{lemma}

\begin{proof}
If $z\in U\otimes_E\cG$, every row vanishing on $U$ kills $z$, so $U_z\subseteq U$.
Conversely $U_z$ is the common kernel of the rows killing $z$, and kernels
commute with the flat extension $E\to\cG$, so $z\in U_z\otimes_E\cG$.  If
$z=B\tau z$, then $B\tau(U_z)$ is an $E$-subspace of the same dimension
(since $\tau$ is a semilinear bijection of $E^r$) and
$z=B\tau z\in B\tau(U_z)\otimes_E\cG$; by minimality $U_z\subseteq B\tau(U_z)$,
hence equality.
\end{proof}

\begin{lemma}\label{lem:exact}
Let $0\to U\to V\to Q\to0$ be the sequence of Lemma~\ref{lem:subobject}.  If
$V$ is full then so are $U$ and $Q$, and $H_Q\colon\cB_w(V)\to\cB_w(Q)$ is
surjective.
\end{lemma}

\begin{proof}
The Betti vectors of $V$ in $U\otimes\cG$ are the vectors $P_U\gamma$ with
$\gamma\in\cB_w(U)$, and they form the kernel of $H_Q$ on $\cB_w(V)$.  Hence
$r_V=\dim\cB_w(V)\le\dim\cB_w(U)+\dim H_Q\cB_w(V)\le r_U+\dim\cB_w(Q)\le
r_U+r_Q=r_V$, and all inequalities are equalities.
\end{proof}

\section{Formal periods}
\label{sec:formal-def}

A \emph{saturated tensor class} $\sC$ is a class of regular Frobenius modules
over $K$ that contains $\mathbf 1$, is closed under direct sums, tensor
products and duals, and contains $U$ and $Q$ whenever it contains $V$ in
Lemma~\ref{lem:subobject}.  The class $\sC(K)$ of all regular Frobenius
modules over $K$ is one.

\begin{definition}\label{def:formal}
The \emph{formal-period algebra} $\cP_K(\sC,w)$ is the commutative $K$-algebra
generated by symbols $[V,\omega,\gamma]$, with $V\in\sC$,
$\omega\in\cD(V)^\vee=K^{1\times r_V}$ and $\gamma\in\cB_w(V)$, subject to the
following rules.
\begin{enumerate}[label=(P\arabic*),leftmargin=*]
\item \emph{Additivity and products.}  The symbol is $K$-linear in $\omega$
and additive in $\gamma$; $[V,\omega,b\gamma]=b(\theta)[V,\omega,\gamma]$
for $b\in F$; $[\mathbf 1,1,1]=1$;
$[V\oplus W,(\omega,\eta),(\gamma,\delta)]=[V,\omega,\gamma]+[W,\eta,\delta]$;
and
\[
  [V,\omega,\gamma]\,[W,\eta,\delta]=[V\otimes W,\omega\otimes\eta,
  \gamma\otimes\delta].
\]
\item \emph{Functoriality.}  For a morphism $H\colon V\to W$ in $\sC$ and
$\lambda\in\cD(W)^\vee$,
$[V,\lambda H(\theta),\gamma]=[W,\lambda,H\gamma]$.
\item \emph{Frobenius--Stokes.}  Let $V\in\sC$, $\gamma\in\cB_w(V)$,
$H\in\Mat_{s\times r_V}(\cO_0)$ and $D\in\GL_s(E)$ with $HB_V=D\,\tau(H)$.
If $\|H\gamma\|<\|D\|^{-1/(q-1)}$, then $[V,\lambda H(\theta),\gamma]=0$ for
every $\lambda\in K^{1\times s}$.
\end{enumerate}
We write $\cP_K$ for $\cP_K(\sC(K),w)$ when the place is clear.
\end{definition}

Here $b(\theta)$ and $H(\theta)$ are defined because elements of $F$ have no
pole at the transcendental point $\theta$ and morphisms are regular at
$a_0=\theta$ (Lemma~\ref{lem:morph-regular}).  The rule (P3) is a finite
condition on rational data and on an approximation of $\gamma$; it does not
impose any numerical equality.

\begin{lemma}[functional relations are formal]\label{lem:formal-relation}
Let $V\in\sC$, $z\in\cB_w(V)$, and let $\ell\in\cO_0^{1\times r_V}$ satisfy
$\ell z=0$ in $\cG$.  Then $[V,\ell(\theta),z]=0$ in $\cP_K(\sC,w)$.
\end{lemma}

\begin{proof}
Let $U=U_z$.  By Lemma~\ref{lem:support}, $B_V\tau(U)=U$; let $P$, $P_U$ and
$B_U$ be as in Lemma~\ref{lem:subobject}, so that $U\in\sC$ and $P_U\colon
U\to V$ is a morphism.  Since $z\in U\otimes\cG$ and $P^{-1}z$ has zero last
coordinates, $z=P_Uz_U$ where $z_U$ consists of the first $\dim U$
coordinates of $P^{-1}z$; the block form~\eqref{eq:block} gives
$z_U=B_U\tau z_U$, so $z_U\in\cB_w(U)$.  The row $\ell$ kills $z$, hence
vanishes on $U$, so $\ell P_U=0$.  By (P2),
\[
  [V,\ell(\theta),z]=[V,\ell(\theta),P_Uz_U]=[U,\ell(\theta)P_U(\theta),z_U]
  =[U,(\ell P_U)(\theta),z_U]=0.\qedhere
\]
\end{proof}

No semisimplicity is used: $U$ need not have a Frobenius-stable complement.

In a saturated tensor class rule (P3) is a consequence of (P2): under its
hypothesis $h=H\gamma$ satisfies $h=D\tau h$ and $\|h\|<\|D\|^{-1/(q-1)}$, so
$h=0$ by Lemma~\ref{lem:threshold}, and Lemma~\ref{lem:formal-relation},
applied to the rows of $\lambda H\in\cO_0^{1\times r_V}$, gives
$[V,\lambda H(\theta),\gamma]=0$.  We keep (P3) in the list because it is the
Frobenius form of Stokes's rule and the form in which relations are certified
in Theorem~\ref{thm:bounded}.

\section{Evaluation at the characteristic point}
\label{sec:evaluation}

An element of $\cG$ cannot in general be evaluated at $\theta$.  Only Betti
vectors are evaluated, by continuation along the backward orbit.

\begin{lemma}\label{lem:orbit-limit}
For every nonzero $f\in\Cw(t)$, $f$ has no zero or pole at $a_i$ for all
large $i$, and $\lim_{i\to\infty}|f(a_i)|=\|f\|$.
\end{lemma}

\begin{proof}
It suffices to treat $f=t-\alpha$, $\alpha\in\Cw$, for which
$\|f\|=\max(1,|\alpha|)$; the $a_i$ are distinct, so each zero and pole
occurs at most once.  If $w=\infty$, then $|a_i|=|\theta|^{1/q^i}>1$ and
$|a_i|\to1$.  If $|\alpha|>1$ then $|a_i-\alpha|=|\alpha|$ once
$|a_i|<|\alpha|$; if $|\alpha|\le1$ then $|a_i-\alpha|=|a_i|\to1$.  If $w$ is
finite, $\theta$ is integral at $w$; write $\theta=\beta+\delta$ with $\beta$
the Teichm\"uller representative of its residue (or $\beta=0$) and
$|\delta|<1$.  Then $a_i=\beta_i+\delta_i$ with $\beta_i=\beta^{1/q^i}$ in a
finite set of roots of unity and zero, and $|\delta_i|=|\delta|^{1/q^i}\to1$
from below, with $\delta\ne0$ because $\theta$ is not algebraic over $\Fq$.
If $|\alpha|>1$ then $|a_i-\alpha|=|\alpha|$.  If $|\alpha|\le1$, write
$\alpha=\gamma+\epsilon$ in the same way; if $\beta_i\ne\gamma$ then
$|a_i-\alpha|=1$, and if $\beta_i=\gamma$ then
$|a_i-\alpha|=|\delta_i-\epsilon|=|\delta_i|$ as soon as
$|\delta_i|>|\epsilon|$.  In all cases $|a_i-\alpha|\to1$.
\end{proof}

For a regular Frobenius module $V$ put $M_V=\max(1,\|B_V\|)$.  A \emph{seed}
for $\gamma\in\cB_w(V)$ is a vector $r\in\Cw(t)^{r_V}$ with
$\|r-\gamma\|<M_V^{-1/(q-1)}$.  Seeds exist, and may be chosen in
$\kbar(t)^{r_V}$ and arbitrarily close to $\gamma$, because $\kbar$ is dense in
$\Cw$ and $\Cw(t)$ is dense in $\cG$.  (The algebraic closure of $k_w$ is
dense in $\Cw$, and each of its elements $\alpha$ is a root of a monic
$f\in k_w[X]$ of some degree $n$; if $g\in k[X]$ is monic of degree $n$ with
coefficients close to those of $f$, its roots $\beta_1,\dots,\beta_n\in\kbar$
satisfy $\prod_j|\alpha-\beta_j|=|g(\alpha)-f(\alpha)|$, which is small, so
some $\beta_j$ is close to $\alpha$.)  For a rational $f$ and $j\ge0$ we have
$(\tau^jf)(a_i)=f(a_{i+j})^{q^j}$ wherever the right side is defined; for a
vector $y$ we write $y^{[q]}$ for the entrywise $q$-th power.

\begin{proposition}[evaluation]\label{prop:evaluation}
Let $V$ be a regular Frobenius module, $\gamma\in\cB_w(V)$, and $r$ a seed for
$\gamma$; put $r_N=(B_V\tau)^Nr$.
\begin{enumerate}[label=(\alph*)]
\item $r_N\to\gamma$ in $\cG$.
\item There is $i_0$ such that for every $i\ge i_0$ the limit
$y_i=\lim_{N\to\infty}r_N(a_i)$ exists, and there are $\epsilon_N\to0$ with
$|y_i-r_N(a_i)|\le\epsilon_N$ for all $i\ge i_0$.
\item $y_i=B_V(a_i)\,y_{i+1}^{[q]}$ for $i\ge i_0$.  Define $y_i$ for
$0\le i<i_0$ by this formula.
\item The $y_i$ do not depend on the seed.  We write $y_i(\gamma)$ and
$\per_w(\gamma)=y_0(\gamma)$.
\item For a morphism $H\colon V\to W$, $y_i(H\gamma)=H(a_i)y_i(\gamma)$;
moreover $y_i(\gamma+\gamma')=y_i(\gamma)+y_i(\gamma')$,
$y_i(b\gamma)=b(a_i)y_i(\gamma)$ for $b\in F$,
$y_i(\gamma\otimes\delta)=y_i(\gamma)\otimes y_i(\delta)$, and $y_i$ is
compatible with direct sums.
\item Let $w=\infty$.  If $B_V$ has polynomial entries and the entries of
$\gamma$ are entire power series in $t$, then $y_i(\gamma)=\gamma(a_i)$ for
every $i\ge0$.
\end{enumerate}
\end{proposition}

\begin{proof}
Write $B=B_V$, $M=M_V$, $\rho=M^{-1/(q-1)}$.  The map $x\mapsto B\tau x$ is
additive and $\|B\tau x\|\le M\|x\|^q$.

(a) $r_N-\gamma=(B\tau)^N(r-\gamma)$ has norm at most
$M^{(q^N-1)/(q-1)}\|r-\gamma\|^{q^N}=\rho\,(\|r-\gamma\|/\rho)^{q^N}\to0$.

(b) Put $e=B\tau r-r=B\tau(r-\gamma)-(r-\gamma)$.  Then
$\|e\|\le\max(M\|r-\gamma\|^q,\|r-\gamma\|)=\|r-\gamma\|<\rho$.  Choose
$M'>M$ and $\eta'$ with $\|e\|<\eta'<M'^{-1/(q-1)}$.  By
Lemma~\ref{lem:orbit-limit} there is $i_0$ such that for all $j\ge i_0$ the
entries of $B$, $e$ and $r$ are regular at $a_j$, $|B(a_j)|\le M'$ and
$|e(a_j)|\le\eta'$.  For $i\ge i_0$,
\[
  r_{N+1}(a_i)-r_N(a_i)=\bigl((B\tau)^Ne\bigr)(a_i)
  =B(a_i)\,B(a_{i+1})^{[q]}\cdots B(a_{i+N-1})^{[q^{N-1}]}\,
   e(a_{i+N})^{[q^N]},
\]
of absolute value at most
$M'^{(q^N-1)/(q-1)}\eta'^{q^N}=\rho'(\eta'/\rho')^{q^N}$ with
$\rho'=M'^{-1/(q-1)}$.  These bounds are summable and independent of $i$,
which gives (b) with $\epsilon_N=\rho'(\eta'/\rho')^{q^N}$.

(c) $r_{N+1}(a_i)=B(a_i)\,(\tau r_N)(a_i)=B(a_i)\,r_N(a_{i+1})^{[q]}$; let
$N\to\infty$.

(d) If $r'$ is another seed, then $(B\tau)^Nr-(B\tau)^Nr'=(B\tau)^N(r-r')$
with $\|r-r'\|<\rho$, and the estimate of (b), with $e$ replaced by $r-r'$,
shows that it tends to $0$ at $a_i$ for all large $i$.  So the two families
agree for large $i$, hence for all $i$ by (c).

(e) Choose a seed $r$ for $\gamma$ so close that $Hr$ is a seed for
$H\gamma$.  From~\eqref{eq:morphism}, $B_W\tau(Hx)=HB_V\tau x$, so
$(B_W\tau)^N(Hr)=H(B_V\tau)^Nr$.  By Lemma~\ref{lem:morph-regular}, $H$ is
regular at every $a_i$; evaluating at $a_i$ for large $i$ and letting
$N\to\infty$ gives $y_i(H\gamma)=H(a_i)y_i(\gamma)$ for large $i$.  For
smaller $i$, by descending induction,
\begin{align*}
  y_i(H\gamma)&=B_W(a_i)\,H(a_{i+1})^{[q]}\,y_{i+1}(\gamma)^{[q]}
  =\bigl(B_W\tau(H)\bigr)(a_i)\,y_{i+1}(\gamma)^{[q]}\\
  &=H(a_i)B_V(a_i)\,y_{i+1}(\gamma)^{[q]}=H(a_i)y_i(\gamma).
\end{align*}
Additivity follows from additivity of $B\tau$, and the case of $b\in F$ from
the morphism $b\colon V\to V$.  For tensor products, if $r$ and $s$ are seeds
close enough to $\gamma$ and $\delta$ then $r\otimes s$ is a seed for
$\gamma\otimes\delta$, and $(B_V\otimes B_W)\tau(r\otimes s)=(B_V\tau
r)\otimes(B_W\tau s)$, so the approximants and their values multiply.  Direct
sums are clear.

(f) Lemma~\ref{lem:entire} proves this for rational $B_V$; for polynomial
$B_V$ there is a shorter argument.  Here $|a_i|\le|\theta|$ for all $i$.  Let $M_1=\max(1,\sup_{|x|\le|\theta|}
|B(x)|)$, and let $r$ be a truncation of $\gamma$ with
$\epsilon=\sup_{|x|\le|\theta|}|r(x)-\gamma(x)|<M_1^{-1/(q-1)}$.  The Gauss
norm is the supremum norm on the closed unit disc, so $\|r-\gamma\|\le\epsilon$
and $r$ is a seed, since $M\le M_1$.  The identity $\gamma=B\tau\gamma$ holds
between entire functions, and $(\tau f)(x)=f(x^{1/q})^q$ for entire $f$, so
$\gamma(a_i)=((B\tau)^N\gamma)(a_i)$ and
\[
  |r_N(a_i)-\gamma(a_i)|=\bigl|\bigl((B\tau)^N(r-\gamma)\bigr)(a_i)\bigr|
  \le M_1^{(q^N-1)/(q-1)}\epsilon^{q^N}\to0
\]
for every $i\ge0$.  Hence $y_i=\gamma(a_i)$ for large $i$; both sides satisfy
the recursion (c), so equality holds for all $i$.
\end{proof}

\begin{proposition}\label{prop:vanishing}
Let $V$ be a regular Frobenius module, $g\in\cB_w(V)$, and
$f\in E[Z_1,\dots,Z_{r_V}]$.
\begin{enumerate}[label=(\alph*)]
\item If $f(t,g)=0$ in $\cG$ and the coefficients of $f$ lie in $\cO_i$, then
$f(a_i,y_i(g))=0$.
\item If $f(t,g)\ne0$, then $\lim_{i\to\infty}|f(a_i,y_i(g))|=\|f(t,g)\|$; in
particular $f(a_i,y_i(g))\ne0$ for all large $i$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Let $d=\deg f$ and let $z_d(Z)$ be the column
$1\oplus Z\oplus Z^{\otimes2}\oplus\cdots\oplus Z^{\otimes d}$, so that
$f(t,Z)=\ell(t)z_d(Z)$ for a row $\ell$ with entries in $\cO_i$, and
$z=z_d(g)$ is a Betti vector of $W=\bigoplus_{j\le d}V^{\otimes j}$.  As in
the proof of Lemma~\ref{lem:formal-relation}, $z=P_Uz_U$ with $P_U\colon
U\to W$ a polynomial morphism, $z_U\in\cB_w(U)$, and $\ell P_U=0$.  By
Proposition~\ref{prop:evaluation}(e),
$y_i(z)=z_d(y_i(g))$ and $y_i(z)=P_U(a_i)y_i(z_U)$, so
$f(a_i,y_i(g))=(\ell P_U)(a_i)\,y_i(z_U)=0$.

(b) Let $c=\|f(t,g)\|>0$, choose a seed and use the notation of
Proposition~\ref{prop:evaluation}.  Since $r_N\to g$, there is $N_0$ with
$\|f(t,r_N)\|=c$ for $N\ge N_0$.  Let $Y=\max(1,2\|g\|)$ and let $A$ bound
$|f_\alpha(a_i)|$ for the coefficients $f_\alpha$ of $f$ and all large $i$
(Lemma~\ref{lem:orbit-limit}).  Enlarging $N_0$, we may assume
$\epsilon_N<1$ for $N\ge N_0$, and $\|r_{N_0}-g\|<\|g\|$ if $g\neq0$, so that
$\|r_{N_0}\|<Y$; if $g=0$ this holds because $\|r_{N_0}-g\|<M_V^{-1/(q-1)}\le1$
by the estimate in~(a).  By Proposition~\ref{prop:evaluation}(b),
$|y_i-r_N(a_i)|\le\epsilon_N<1$ for all $N\ge N_0$ and $i\ge i_0$, so also
$|r_N(a_i)-r_{N_0}(a_i)|<1$; and $|r_{N_0}(a_i)|\to\|r_{N_0}\|$ by
Lemma~\ref{lem:orbit-limit}, applied to the entries.  So there is $i_1$,
independent of $N$, with $|r_N(a_i)|\le Y$ and $|y_i|\le Y$ for all $N\ge N_0$
and $i\ge i_1$.  For such $N$ and $i$ the ultrametric inequality gives
$|f(a_i,y_i)-f(a_i,r_N(a_i))|\le AY^d\epsilon_N$ with $d=\deg f$.  Fix $N$
with $AY^d\epsilon_N<c$.  Since $f(a_i,r_N(a_i))$ is the value at $a_i$ of the
nonzero rational function $f(t,r_N)$, Lemma~\ref{lem:orbit-limit} gives
$|f(a_i,r_N(a_i))|\to c$, and therefore $|f(a_i,y_i)|=|f(a_i,r_N(a_i))|$ for
all large $i$.
\end{proof}

\begin{corollary}\label{cor:per}
The assignment $[V,\omega,\gamma]\mapsto\omega\,\per_w(\gamma)$ extends to a
$K$-algebra homomorphism $\per_w\colon\cP_K(\sC,w)\to\Cw$.
\end{corollary}

\begin{proof}
(P1) and (P2) hold by Proposition~\ref{prop:evaluation}(e).  For (P3),
$h=H\gamma$ satisfies $D\tau h=D\tau(H)\tau\gamma=HB_V\tau\gamma=h$, so $h=0$
by Lemma~\ref{lem:threshold}; then Proposition~\ref{prop:vanishing}(a),
applied to the linear form $\lambda H(t)Z$, gives
$\lambda H(\theta)\per_w(\gamma)=0$.
\end{proof}

\begin{lemma}\label{lem:field-of-values}
Let $L\subseteq\Cw$ be a complete subfield containing $\theta$.  If $B_V$ has
coefficients in $L$ and $\gamma$ has a seed in $L(t)^{r_V}$, then
$\per_w(\gamma)\in L^{r_V}$.
\end{lemma}

\begin{proof}
For $i\ge i_0$, Proposition~\ref{prop:evaluation}(c) gives
$y_0=\prod_{j<i}(\tau^jB_V)(\theta)\cdot y_i^{[q^i]}$, and
$y_i^{[q^i]}=\lim_N(\tau^ir_N)(\theta)$.  The matrices $\tau^jB_V$ and
$\tau^ir_N$ have coefficients in $L$, and $L$ is closed.
\end{proof}

\begin{lemma}[entire solutions at $\infty$]\label{lem:entire}
Let $w=\infty$, let $V$ be a regular Frobenius module over $K$, and let
$\gamma\in\cB_\infty(V)$ have entries that are entire power series in $t$.  Then
$y_i(\gamma)=\gamma(a_i)$ for every $i\ge0$; in particular
$\per_\infty(\gamma)=\gamma(\theta)$.
\end{lemma}

\begin{proof}
Write $B=B_V$, $M=M_V$ and $\gamma=\sum_{n\ge0}c_nt^n$ with
$c_n\in\Ci^{r_V}$ and $|c_n|^{1/n}\to0$.  Entire power series lie in the
completion of $\Ci[t]$ for the Gauss norm, the Tate algebra of the closed unit
disc, which is a subring of $\cG$.  Recall $|a_j|=|\theta|^{1/q^j}$, which
decreases to $1$.

\emph{The recursion for the values.}  Let $Q\in K[t]$ be the least common
denominator of the entries of $B$, written in lowest terms.  Since $B$ is
regular at every $a_i$, $Q(a_i)\neq0$.  The power series
$\tau\gamma=\sum_nc_n^{[q]}t^n$ is entire, so the entries of
$Q\gamma-(QB)\,\tau\gamma$ are entire power series.  Their image in $\cG$ is
$Q(\gamma-B\tau\gamma)=0$, so they vanish as power series, hence as functions
on $\Ci$.  Evaluate at $t=a_i$ and use
$(\tau\gamma)(a_i)=\sum_nc_n^{[q]}a_{i+1}^{qn}=\gamma(a_{i+1})^{[q]}$:
\begin{equation}\label{eq:entire-rec}
  \gamma(a_i)=B(a_i)\,\gamma(a_{i+1})^{[q]}\qquad(i\ge0).
\end{equation}

\emph{Large $i$.}  Choose $M'>M$, and by Lemma~\ref{lem:orbit-limit} an $i_0$
with $|B(a_j)|\le M'$ for all $j\ge i_0$.  Put $\rho'=M'^{-1/(q-1)}$ and
$\rho_0=|a_{i_0}|\ge1$, so $|a_j|\le\rho_0$ for $j\ge i_0$.  Since $\gamma$ is
entire, $|c_n|\rho_0^n\to0$.  Choose $n_0$ with
$\epsilon:=\sup_{n>n_0}|c_n|\rho_0^n<\rho'$, and let
$r=\sum_{n\le n_0}c_nt^n$.  Then $e:=r-\gamma=-\sum_{n>n_0}c_nt^n$ satisfies
$|e(z)|\le\epsilon$ for $|z|\le\rho_0$, and
$\|e\|=\sup_{n>n_0}|c_n|\le\epsilon<\rho'<M^{-1/(q-1)}$.  So $r$ is a seed for
$\gamma$.  Put $r_N=(B\tau)^Nr$.  For $i\ge i_0$ and $N\ge1$, iterating
$r_{N'+1}(a_j)=B(a_j)\,r_{N'}(a_{j+1})^{[q]}$ (proof of
Proposition~\ref{prop:evaluation}(c)) gives
$r_N(a_i)=B(a_i)\,B(a_{i+1})^{[q]}\cdots B(a_{i+N-1})^{[q^{N-1}]}\,r(a_{i+N})^{[q^N]}$,
and iterating~\eqref{eq:entire-rec} gives the same formula with $\gamma$ in
place of $r$; subtracting,
\[
  r_N(a_i)-\gamma(a_i)=B(a_i)\,B(a_{i+1})^{[q]}\cdots
  B(a_{i+N-1})^{[q^{N-1}]}\,e(a_{i+N})^{[q^N]} .
\]
Its absolute value is at most
$M'^{(q^N-1)/(q-1)}\epsilon^{q^N}=\rho'(\epsilon/\rho')^{q^N}$, which tends to
$0$.  Hence $\lim_Nr_N(a_i)=\gamma(a_i)$ for every $i\ge i_0$.  By
Proposition~\ref{prop:evaluation}(b) and~(d), $y_i(\gamma)=\gamma(a_i)$ for all
large $i$.  Both families satisfy the recursion of
Proposition~\ref{prop:evaluation}(c), by~(c) and by~\eqref{eq:entire-rec}
respectively, so by descending induction they agree for every $i\ge0$.
\end{proof}

\section{The structure of the formal-period algebra}
\label{sec:structure}

\subsection{Packets}

A \emph{packet} is a finite family $g=(\gamma_1,\dots,\gamma_m)$ of Betti
vectors $\gamma_j\in\cB_w(V_j)$ of regular Frobenius modules over $K$; we
identify it with the concatenated column $g\in\cG^n$, $n=\sum r_{V_j}$, a
Betti vector of $V_g=\bigoplus_jV_j$.  Put
\begin{gather*}
  \cI(g)=\{f\in\cO_0[Z_1,\dots,Z_n]: f(t,g)=0\},\qquad
  R(g)=K[Z]/\operatorname{sp}\cI(g),\\
  A(g)=K[t][g]\subseteq\cG,\qquad R_i(g)=A(g)/(t-a_i)A(g),\qquad
  D(g)=\trdeg_{\Cw(t)}\Cw(t)(g),
\end{gather*}
where $\operatorname{sp}\colon\cO_0[Z]\to K[Z]$ sets $t=\theta$.  We call
$R(g)$ the \emph{packet algebra}.

\begin{lemma}\label{lem:R0}
The map $Z\mapsto g$ induces an isomorphism $R(g)\cong R_0(g)$, and
$R_i(g)\cong K[Z]/\operatorname{sp}_{a_i}\{f\in\cO_i[Z]:f(t,g)=0\}$ for every
$i$.  The point $y_i(g)\in\Cw^n$ is a $\Cw$-point of $\Spec R_i(g)$.
\end{lemma}

\begin{proof}
$A(g)=K[t][Z]/\cI'$ with $\cI'=\{f\in K[t][Z]:f(t,g)=0\}$, so
$R_0(g)=K[Z]/\operatorname{sp}\cI'$.  Every $f\in\cI(g)$ is $f_1/c$ with
$f_1\in\cI'$ and $c\in K[t]$, $c(\theta)\ne0$; so $\operatorname{sp}\cI'=
\operatorname{sp}\cI(g)$.  The same argument works at $a_i$, and the last
assertion is Proposition~\ref{prop:vanishing}(a).
\end{proof}

\subsection{Transport along the backward orbit}

The automorphism $\tau$ of $\cG$ maps $\cO_{i+1}$ onto $\cO_i$, $t-a_{i+1}$ to
$t-a_i$, and $g$ to $\tau g=B_{V_g}^{-1}g$, where $B_{V_g}^{\pm1}$ have
entries in $\cO_i$.  Hence it restricts to ring isomorphisms
$\cO_{i+1}[g]\to\cO_i[g]$ and induces ring isomorphisms
\begin{equation}\label{eq:transport}
  \bar\tau\colon R_{i+1}(g)\xrightarrow{\ \sim\ }R_i(g),\qquad
  \bar\tau(cx)=c^q\,\bar\tau(x)\quad(c\in K),
\end{equation}
with $\bar\tau(\bar g)=B_{V_g}(a_i)^{-1}\bar g$ on the images $\bar g$ of the
coordinates.  Thus $R_i(g)\cong R_{i+1}(g)\otimes_{K,\varphi}K$, where
$\varphi(c)=c^q$, as $K$-algebras.  Extending by $x\otimes c\mapsto
\bar\tau(x)\otimes c^q$ gives a ring isomorphism
$R_{i+1}(g)\otimes_K\Cw\to R_i(g)\otimes_K\Cw$; the induced isomorphism of
schemes $\Spec(R_i(g)\otimes\Cw)\to\Spec(R_{i+1}(g)\otimes\Cw)$ maps the point
$y_i(g)$ to the point $y_{i+1}(g)$, because on coordinates it is
$y\mapsto(B_{V_g}(a_i)^{-1}y)^{[1/q]}$ and
$y_i(g)=B_{V_g}(a_i)\,y_{i+1}(g)^{[q]}$
(Proposition~\ref{prop:evaluation}(c)).  The transports are compatible with
the maps $R_i(g)\to R_i(g,g')$ for a larger packet.

\subsection{The structure proposition}

\begin{proposition}\label{prop:structure}
Let $g$ be a packet over $K$ and put $L=K(t)(g)$.
\begin{enumerate}[label=(\arabic*)]
\item $L/K(t)$ is a regular extension.
\item $\trdeg_{K(t)}L=D(g)$; more precisely, for every $d$ the space of
$\Cw(t)$-linear relations among the entries of $z_d(g)$ is spanned by
$K(t)$-linear relations.
\item $R(g)$ is a geometrically integral $K$-algebra of dimension $D(g)$.
\item The point $\per_w(g)=y_0(g)$ is a smooth point of
$\Spec(R(g)\otimes_K\Cw)$.
\item For every packet $g'$, the natural map $R(g)\to R(g,g')$ is injective.
\item For every $d$, the $K$-linear relations among the images in $R(g)$ of
the entries of $z_d(Z)$ are exactly the rows $\ell(\theta)$ with
$\ell\in\cO_0^{1\times N}$ and $\ell\,z_d(g)=0$.
\end{enumerate}
\end{proposition}

No incidence statement and no transcendence criterion is used in this
proposition.

\begin{proof}
Write $E=K(t)$, $V=V_g$ and $B=B_V$.

(1) Since $\tau E=E$ and $\tau g=B^{-1}g$, $g=B\tau g$, we have $\tau L=L$.
Let $H$ be the algebraic closure of $E$ in $L$; it is finite over $E$ and
$\tau H=H$.  The element $t$ is not a $p$-th power in $\cG$: a $p$-th root
would have norm $1$ and residue a $p$-th root of $t$ in $\Fbar(t)$.  Since
$K$ is perfect, $E^{1/p}=K(t^{1/p})$, so $E$ has no nontrivial purely
inseparable extension inside $\cG$.  Let $H_s$ be the separable closure of
$E$ in $H$; it is $\tau$-stable.  Let $\cO_H$ be the integral closure of
$K[t]$ in $H_s$ and $\Sigma$ the divisor of poles of $t$ on the smooth
projective curve over $K$ with function field $H_s$.  The automorphism
$\tau$ of $H_s$ permutes the places of $H_s$, fixes $t$, and hence preserves
$\Sigma$; so the Riemann--Roch spaces $\mathcal L(n\Sigma)$, which are
finite-dimensional over $K$ with union $\cO_H$, are $\tau$-stable.  On each,
$\tau$ is an injective $q$-semilinear map of a finite-dimensional space over
the perfect field $K$, hence bijective.  A finite-dimensional $K$-vector
space $X$ with a bijective $q$-semilinear map $\phi$ has a basis of
$\phi$-fixed vectors: in a basis, $\phi(x)=x$ reads $x_i=\sum_jc_{ij}x_j^q$
with $(c_{ij})$ invertible, a system whose quotient algebra
$K[X_1,\dots,X_m]/(X_i^q-\sum_jc'_{ij}X_j)$ has dimension $q^m$ (the leading
monomials $X_i^q$ are pairwise coprime) and invertible Jacobian, so it has
$q^m$ solutions over the algebraically closed $K$; they form an
$\Fq$-space of dimension $m$, and $\Fq$-independent fixed vectors are
$K$-independent by the argument of Lemma~\ref{lem:independence}.  The fixed
vectors of $\tau$ in $H_s\subset\cG$ lie in $F$ (Lemma~\ref{lem:fixed}).  So
$\mathcal L(n\Sigma)\subseteq KF\subseteq E$ for all $n$, $\cO_H\subseteq E$,
and $H_s=E$; then $H=E$.  Finally $t\notin L^p$, so $L$ and
$E^{1/p}=E(t^{1/p})$ are linearly disjoint over $E$, and the finitely
generated extension $L/E$ is separable \cite[VIII, Proposition~4.1]{Lan02}.
Separable with $E$ algebraically closed in $L$ is regular.

(2) Let $z=z_d(g)\in\cG^N$; it is a Betti vector of
$W=\bigoplus_{j\le d}V^{\otimes j}$.  Let $\mathcal W\subseteq\Cw(t)^N$ be the
least $\Cw(t)$-subspace with $z\in\mathcal W\otimes\cG$; by
Lemma~\ref{lem:support} over $\Cw(t)$, $B_W\tau(\mathcal W)=\mathcal W$.
Choose a set $J$ of $\dim\mathcal W$ coordinates on which $\mathcal W$
projects isomorphically, and write $\mathcal W=\{x:x_{J^c}=Mx_J\}$ with $M$ a
matrix over $\Cw(t)$.  Then $\tau(\mathcal W)=\{x:x_{J^c}=\tau(M)x_J\}$, and
$\mathcal W=B_W\tau(\mathcal W)$ expresses $M$ as $YX^{-1}$, where $X$ and $Y$
are polynomial in the entries of $\tau(M)$ with coefficients in $E$.  Let
$J_0$ be the field generated over $K$ by the coefficients of the entries of
$M$, each written as a reduced quotient with monic denominator.  The formula
gives $J_0\subseteq K J_0^q=J_0^q$ (as $K=K^q$), so $J_0=J_0^q$.  If $J_0$
had transcendence degree $b$ over $K$, a separating transcendence basis
$z_1,\dots,z_b$ would give $[J_0:J_0^q]=[J_0:K(z)][K(z):K(z^q)]/
[J_0^q:K(z^q)]=q^b$; so $b=0$, and $J_0=K$ since $K$ is algebraically
closed.  Hence $\mathcal W=\mathcal W_0\otimes_E\Cw(t)$ with
$\mathcal W_0\subseteq E^N$, and the $E$-rows killing $z$ are exactly the
rows killing $\mathcal W_0$.  So for every $d$ the dimension of the span of
the monomials of degree at most $d$ in $g$ is the same over $E$ and over
$\Cw(t)$, and the two transcendence degrees agree.

(3) $A(g)$ is a domain, of finite type and flat over $K[t]$ (it is
torsion-free), and its generic fibre $A(g)\otimes E=E[g]$ is geometrically
integral of dimension $D(g)$ by (1) and (2).  The set of points of
$\Spec K[t]$ over which the fibre is geometrically integral is constructible
\cite[Th\'eor\`eme~9.7.7(iv)]{EGA4} and contains the generic point, so it
contains a dense open set; shrinking it, the fibres over it are nonempty of
dimension $D(g)$ \cite[II, Exercises~3.22(c), 3.19, 3.18(b) and 3.20(e)]{Har77}.
It contains $a_N$ for some $N$, because the $a_i$ are infinitely many
distinct points.  So $R_N(g)$ is geometrically integral of dimension
$D(g)$, and by~\eqref{eq:transport} so is
$R_0(g)\cong R_N(g)\otimes_{K,\varphi^N}K$, which is $R(g)$ by
Lemma~\ref{lem:R0}.

(4) The generic fibre is geometrically reduced, so its smooth locus is a
dense open set; since $A(g)$ is flat over $K[t]$, the smooth locus of
$\Spec A(g)\to\Spec K[t]$ is an open set meeting the generic fibre, and it
contains $D(h)$ for some nonzero $h\in A(g)$.  Write $h=f(t,g)$ with
$f\in K[t][Z]$.  By Proposition~\ref{prop:vanishing}(b),
$f(a_i,y_i(g))\neq0$ for all large $i$, so the point $y_i(g)$ of
$\Spec(R_i(g)\otimes\Cw)$ lies in the base change of $D(h)$, which is smooth;
hence $\Spec(R_i(g)\otimes\Cw)$ is smooth at $y_i(g)$.  The scheme
isomorphisms of the transport map $y_0(g)$ to $y_i(g)$, and over the
algebraically closed field $\Cw$ smoothness at a rational point is
regularity of the local ring, which isomorphisms preserve.

(5) Put $A=A(g)\subseteq A'=A(g,g')$, domains with $A'$ of finite type over
$A$.  By generic freeness \cite[Theorem~14.4]{Eis95}, \cite[Tag~051R]{Stacks}
there is $0\ne b\in A$ with $A'_b$ free over $A_b$; it is nonzero, hence
faithfully flat, so $N\to N\otimes_{A_b}A'_b$ is injective for every
$A_b$-module $N$ \cite[(4.C)(i); for faithful flatness, Theorem~2]{Mat80}.
Write $b=f(t,g)$.  For all large $i$, $f(a_i,y_i(g))\ne0$
(Proposition~\ref{prop:vanishing}(b)), so the image $\bar b$ of $b$ in
$R_i(g)$ is nonzero; we may take $i$ so large that $R_i(g)$ is a domain, by
(3) and its proof.  Then $R_i(g)\to R_i(g)_{\bar b}\to R_i(g,g')_{\bar b}$ is
injective, and it factors through $R_i(g)\to R_i(g,g')$, which is therefore
injective.  The transports carry this to $i=0$.

(6) Let $z=z_d(g)$ and $\rho=\dim_E\operatorname{span}_E(z_1,\dots,z_N)$.
The module $\Lambda=\{\ell\in\cO_0^{1\times N}:\ell z=0\}$ is saturated of
rank $N-\rho$ in $\cO_0^{1\times N}$, hence a direct summand over the
discrete valuation ring $\cO_0$, so $\Lambda(\theta)=\{\ell(\theta):\ell\in
\Lambda\}$ has dimension $N-\rho$; its elements are relations among the
images by Lemma~\ref{lem:R0}.  It remains to see that the images span a
space of dimension at least $\rho$.  Choose entries $z_{j_1},\dots,z_{j_\rho}$
linearly independent over $E$.  By generic freeness there is $0\ne c\in K[t]$
with $A(g)_c$ free over $K[t]_c$; the coordinates of the chosen entries in a
basis involve finitely many basis elements and have a nonzero
$\rho\times\rho$ minor $\mu\in K[t]_c$.  For every $i$ with
$c(a_i)\mu(a_i)\neq0$ the images in $R_i(g)$, which is free over $K$ on the
reduced basis, are $K$-linearly independent.  Since $\tau z=B_W^{-1}z$, the
transport~\eqref{eq:transport} maps the $K$-span of the images of the entries
of $z$ in $R_{i+1}(g)$ bijectively and semilinearly onto the corresponding
span in $R_i(g)$, preserving dimension; so the dimension at $i=0$ is at
least $\rho$.
\end{proof}

\subsection{The formal-period algebra as a union of packet algebras}

For a packet $g$ of Betti vectors of modules in a saturated tensor class
$\sC$, let $\iota_g\colon K[Z]\to\cP_K(\sC,w)$ send the coordinate $Z_\nu$
belonging to $\gamma_j$ to the symbol $[V_j,e_\nu^\vee,\gamma_j]$.

\begin{theorem}\label{thm:colimit}
Let $\sC$ be a saturated tensor class.  For every packet $g$ in $\sC$, the map
$\iota_g$ factors through an injective homomorphism
$\iota_g\colon R(g)\to\cP_K(\sC,w)$, and $\per_w\circ\iota_g$ is evaluation at
$\per_w(g)$.  The algebra $\cP_K(\sC,w)$ is the directed union of the images
$\iota_g(R(g))$; in particular it is a domain.
\end{theorem}

\begin{proof}
\emph{$\iota_g$ is defined on $R(g)$.}  Let $f\in\cI(g)$ have degree at most
$d$, and write $f=\ell(t)z_d(Z)$ with $\ell\in\cO_0^{1\times N}$.  Then
$\ell z_d(g)=0$, and $z_d(g)$ is a Betti vector of $W=\bigoplus_{j\le
d}V_g^{\otimes j}\in\sC$.  By Lemma~\ref{lem:formal-relation},
$[W,\ell(\theta),z_d(g)]=0$, and by (P1) this symbol equals
$\iota_g(\operatorname{sp}f)$.

\emph{Directed system.}  We index packets by finite sets of pairs
$(V,\gamma)$, ordered by inclusion; an inclusion $g\subseteq g'$ induces
$R(g)\to R(g')$, compatible with the $\iota$'s.  (A repeated Betti vector
changes nothing: its two coordinate blocks are identified in $R(g')$ by a
linear relation in $\cI(g')$.)  Let $\mathcal R$ be the
colimit, with $\iota\colon\mathcal R\to\cP_K(\sC,w)$.  Every symbol
$[V,\omega,\gamma]$ is $\iota_\gamma(\omega Z)$, and products of
$\iota$-images lie in the image of a larger packet, so $\iota$ is
surjective.

\emph{An inverse.}  Define $\psi$ on symbols by
$\psi[V,\omega,\gamma]=\omega\bar Z_\gamma\in R(\gamma)\to\mathcal R$, where
$\bar Z_\gamma$ is the image of the coordinates.  The rules hold in
$\mathcal R$, because each is the specialization at $t=\theta$ of a
functional identity with coefficients in $\cO_0$ in a suitable packet:
$\gamma+\gamma'-(\gamma+\gamma')=0$; $b\gamma-b\cdot\gamma=0$ for $b\in F$;
$1-1=0$ for the unit; $(\gamma\otimes\delta)-\gamma\otimes\delta=0$ for
products; $H\gamma-H\cdot\gamma=0$ with $H$ regular at $\theta$ for (P2); and
for (P3), $H\gamma=0$, which holds because $H\gamma$ is a solution of
$h=D\tau h$ below the threshold of Lemma~\ref{lem:threshold}.  So $\psi$ is a
homomorphism, and $\psi\circ\iota$ is the identity on generators; hence
$\iota$ is an isomorphism.  By Proposition~\ref{prop:structure}(5) the
transition maps are injective, so each $R(g)\to\mathcal R$ is injective, and
$\mathcal R$ is a directed union of domains.  Finally
$\per_w(\iota_g(Z))=\per_w(g)$ by the definition of $\per_w$.
\end{proof}

\begin{corollary}\label{cor:kernel-prime}
For every packet $g$, $P_g:=\ker(\per_w|_{R(g)})$ is a prime ideal with
$\height P_g=D(g)-\trdeg_KK(\per_w(g))$, and $\per_w$ is injective on
$\cP_K(\sC,w)$ if and only if $\trdeg_KK(\per_w(g))=D(g)$ for every packet
$g$ in $\sC$.
\end{corollary}

\begin{proof}
$R(g)/P_g\cong K[\per_w(g)]\subseteq\Cw$ is a domain of dimension
$\trdeg_KK(\per_w(g))$, and in a finitely generated $K$-domain
$\height P+\dim R/P=\dim R$ \cite[Corollary~14.5(1)]{Mat80}; by
Proposition~\ref{prop:structure}(3), $\dim R(g)=D(g)$.  A prime of height
zero in a domain is zero.  The last assertion follows from
Theorem~\ref{thm:colimit}.
\end{proof}

\section{Dual \texorpdfstring{$t$}{t}-motives over \texorpdfstring{$\kbar$}{kbar}, and the Carlitz motive over a transcendental base}
\label{sec:ABP}

In this section $w=\infty$.  Let $\TT\subset\cG$ be the Tate algebra of
power series over $\Ci$ converging on the closed unit disc, and let $\EE$ be
the ring of power series $\sum_ia_it^i$ with $a_i\in\kbar$,
$\lim_i|a_i|^{1/i}=0$, and $[k_\infty(a_0,a_1,\dots):k_\infty]<\infty$.  For a
series $f$ we write $f^{(-1)}=\tau^{-1}f$.

\begin{definition}\label{def:dual-motive}
A \emph{rigid analytically trivial dual $t$-motive} over $\kbar$ is, for the
purposes of this paper, a matrix $\Phi\in\Mat_r(\kbar[t])$ with
$\det\Phi=c(t-\theta)^s$, $c\in\kbar^\times$, $s\ge0$, for which there is
$\Psi\in\GL_r(\TT)$ with $\Psi^{(-1)}=\Phi\Psi$.  Its regular Frobenius
module is $B_\Phi=\tau(\Phi)$.  Let $\sT$ be the smallest saturated tensor
class of regular Frobenius modules over $\kbar$ containing all $B_\Phi$.
\end{definition}

Applying $\tau$ to $\Psi^{(-1)}=\Phi\Psi$ gives $\Psi=B_\Phi\,\tau\Psi$, and
$\det B_\Phi=c^q(t-\theta^q)^s$ is nonzero at every $a_i$, because
$\theta$ is transcendental; so $B_\Phi$ is regular.  We use two results of
Anderson, Brownawell and Papanikolas.

\begin{theorem}[{\cite[Proposition~3.1.3, Theorem~3.1.1]{ABP04}}]
\label{thm:ABP}
Let $\Phi\in\Mat_\ell(\kbar[t])$ with $\det\Phi=c(t-\theta)^s$,
$c\in\kbar^\times$.
\begin{enumerate}[label=(\alph*)]
\item If $\psi\in\Mat_{\ell\times1}(\TT)$ satisfies $\psi^{(-1)}=\Phi\psi$, then
$\psi\in\Mat_{\ell\times1}(\EE)$.
\item If $\psi\in\Mat_{\ell\times1}(\EE)$ satisfies $\psi^{(-1)}=\Phi\psi$ and
$\rho\in\kbar^{1\times\ell}$ satisfies $\rho\,\psi(\theta)=0$, then there is
$P\in\kbar[t]^{1\times\ell}$ with $P(\theta)=\rho$ and $P\psi=0$.
\end{enumerate}
\end{theorem}

\begin{lemma}\label{lem:frames}
Every $V\in\sT$ is full.  For a generator $B_\Phi$ with frame $\Psi$, the
Betti vectors are the $\Psi b$ with $b\in F^r$, and
$\per_\infty(\Psi b)=\Psi(\theta)\,b(\theta)$.  The Betti vectors of
$B_\Phi^\vee$ are the $\Psi^{-\top}b$, the matrix $\Psi(\theta)$ is
invertible, and $\per_\infty(\Psi^{-\top}b)=\Psi(\theta)^{-\top}b(\theta)$.
\end{lemma}

\begin{proof}
The columns of $\Psi$ are Betti vectors and are linearly independent over
$\cG$, so they form an $F$-basis of $\cB_\infty(B_\Phi)$
(Lemma~\ref{lem:independence}).  By Theorem~\ref{thm:ABP}(a) they are entire,
and $B_\Phi$ is polynomial, so $\per_\infty$ of a column is its value at
$\theta$ (Proposition~\ref{prop:evaluation}(f)); the formula for $\Psi b$
follows from Proposition~\ref{prop:evaluation}(e).  From $\Psi=B_\Phi\tau\Psi$
we get $\Psi^{-\top}=B_\Phi^{-\top}\tau(\Psi^{-\top})$, so the columns of
$\Psi^{-\top}$ are an $F$-basis of $\cB_\infty(B_\Phi^\vee)$.  For columns
$\psi_i$ of $\Psi$ and $\psi'_j$ of $\Psi^{-\top}$, the morphism
$\mathrm{ev}$ sends $\psi_i\otimes\psi'_j$ to the constant
$\psi_j'^{\top}\psi_i=\delta_{ij}$; by Proposition~\ref{prop:evaluation}(e),
$\per_\infty(\psi'_j)^\top\per_\infty(\psi_i)=\delta_{ij}$.  Hence $\Psi(\theta)$
is invertible with $\per_\infty(\Psi^{-\top})=\Psi(\theta)^{-\top}$.  The class of
full modules is a saturated tensor class: direct sums and tensor products of
full modules are full (Kronecker products of frames are invertible), the
dual of a full module with frame $\Psi_V$ is full with frame
$\Psi_V^{-\top}$, and subobjects and quotients are full by
Lemma~\ref{lem:exact}.  It contains the generators and their duals, hence
contains $\sT$.
\end{proof}

In particular, for $\gamma=\Psi b$ the value $\per_\infty(\gamma)$ is the
value at $\theta$ of the entire function $\Psi b$ computed through the frame,
and it does not depend on the frame.  In the formal algebra, (P2) applied to
$\mathrm{ev}\colon V\otimes V^\vee\to\mathbf 1$ gives
$\Pi_{V^\vee}^{\top}\Pi_V=I$ for the matrices $\Pi_V=([V,e_i^\vee,\psi_j])_{i,j}$
and $\Pi_{V^\vee}$ of formal periods of the frames, so the formal determinant
of a frame is a unit.

\begin{proposition}[a reformulation of {\cite[Theorem~3.1.1]{ABP04}}]
\label{prop:ABP}
The evaluation map
\[
  \per_\infty\colon\cP_{\kbar}(\sT,\infty)\to\Ci
\]
is injective.
\end{proposition}

\begin{proof}
By Theorem~\ref{thm:colimit} it suffices to show that $\per_\infty$ is
injective on $R(g)$ for every packet $g$ in $\sT$.  The modules of $g$ are
built from finitely many generators $B_{\Phi_1},\dots,B_{\Phi_m}$ with frames
$\Psi_1,\dots,\Psi_m$ by finitely many direct sums, tensor products, duals,
subobjects and quotients.  Let $G_1$ be the packet of the columns of the
$\Psi_j$, let $G_0$ be $G_1$ together with the columns of the
$\Psi_j^{-\top}$, and let $g^*$ be the packet consisting of $g$, $G_0$ and the
columns of frames $\Psi_V$ of all intermediate modules $V$, chosen as
follows: Kronecker products of frames for tensor products, block sums for
direct sums, $\Psi_V^{-\top}$ for duals, and for a subobject $U$ and quotient
$Q$ of $V$ as in Lemma~\ref{lem:subobject} the blocks of
$P^{-1}\Psi_VC=\left(\begin{smallmatrix}\Psi_U&*\\0&\Psi_Q\end{smallmatrix}
\right)$, where $C\in\GL(F)$ makes the first columns of $\Psi_VC$ a basis of
the Betti vectors lying in $U\otimes\cG$ (Lemma~\ref{lem:exact}).

Let $S\subseteq R(g^*)$ be the $\kbar$-subalgebra generated by the images of
the coordinates of $G_0$.  We claim that for every intermediate $V$ the
entries of $\bar\Pi_V$, the image of the frame $\Psi_V$ in $R(g^*)$, lie in
$S$ and $\det\bar\Pi_V$ is a unit of $S$.  For a generator,
$\bar\Pi_{V^\vee}^{\top}\bar\Pi_V=I$ in $R(g^*)$, as the specialization of the
functional identity $\Psi^{-1}\Psi=I$; so $\det\bar\Pi_V$ has inverse
$\det\bar\Pi_{V^\vee}\in S$.  The claim passes to block sums and Kronecker
products; to duals, since $\bar\Pi_{V^\vee}=\bar\Pi_V^{-\top}$; and to
subobjects and quotients, since the identity $P^{-1}\Psi_VC=
\left(\begin{smallmatrix}\Psi_U&*\\0&\Psi_Q\end{smallmatrix}\right)$ has
coefficients regular at $\theta$ and specializes to
$P(\theta)^{-1}\bar\Pi_VC(\theta)$, with $\det P(\theta)\in\kbar^\times$ and
$\det C(\theta)\neq0$, so that $\det\bar\Pi_U\det\bar\Pi_Q$ is a unit.  Every
Betti vector of an intermediate $V$ is $\Psi_Vb$ with $b\in F^{r_V}$
(Lemma~\ref{lem:frames}), whose image is $\bar\Pi_Vb(\theta)$.  So $R(g^*)$ is
generated by $S$, which is the image of $R(G_0)$; since $R(g)\to R(g^*)$ and
$R(G_0)\to R(g^*)$ are injective (Proposition~\ref{prop:structure}(5)), it
suffices to show that $\per_\infty$ is injective on $R(G_0)$.

The algebra $R(G_0)$ is generated by $R(G_1)$ and the inverse of
$\delta=\prod_j\det\bar\Pi_{\Psi_j}$, so every element is $\delta^{-n}f$ with
$f\in R(G_1)$, and $\per_\infty(\delta)\neq0$.  It remains to treat
$f\in R(G_1)$ with $\per_\infty(f)=0$.  Let $\psi$ be the column of all columns
of all $\Psi_j$; it satisfies $\psi^{(-1)}=\Phi'\psi$ with $\Phi'$ block
diagonal, the block $\Phi_j$ occurring once for each column of $\Psi_j$.  Write $f=\rho\,z_d(Z)$ with
$\rho\in\kbar^{1\times N}$.  The column $z_d(\psi)$ satisfies
$z_d(\psi)^{(-1)}=\Phi_d\,z_d(\psi)$ with
$\Phi_d=1\oplus\Phi'\oplus\Phi'^{\otimes2}\oplus\cdots\oplus\Phi'^{\otimes d}$,
a polynomial matrix whose determinant is a nonzero constant times a power of
$t-\theta$; its entries lie in $\EE$, which is a ring, by
Theorem~\ref{thm:ABP}(a).  By Lemma~\ref{lem:frames},
$\per_\infty(f)=\rho\,z_d(\psi)(\theta)=0$.  Theorem~\ref{thm:ABP}(b) gives
$P\in\kbar[t]^{1\times N}$ with $P(\theta)=\rho$ and $P\,z_d(\psi)=0$.  Then
$P(t)z_d(Z)\in\cI(G_1)$ and its specialization is $\rho z_d(Z)$, so $f=0$ in
$R(G_1)$.
\end{proof}

\begin{remark}\label{rem:ABP-credit}
The arithmetic inputs of Proposition~\ref{prop:ABP} are
Theorem~\ref{thm:ABP}(a) and~(b), that is,
\cite[Proposition~3.1.3 and Theorem~3.1.1]{ABP04}.  The deduction is the
tensor-power argument of \cite[proof of Theorem~5.2.2]{Pap08}; Anderson,
Brownawell and Papanikolas instead rule out the linear relations among
$\Gamma$-monomials with their Theorem~3.1.1 in the form of
\cite[Proposition~4.4.3]{ABP04} (see \cite[\S1.3.7]{ABP04}), and pass from
linear to algebraic relations through the group structure of the
$\Gamma$-monomials \cite[Proposition~6.2.3]{ABP04}.  The
rules (P1)--(P3) record that the lifted relation $P\,z_d(\psi)=0$ is a formal
relation.
\end{remark}

The base field cannot be enlarged without changing the rules.  The following
is the function-field form of the relation $Z-2\pi i=0$ for $\mathbb{G}_m$ over
$\overline{\mathbb{Q}(\pi)}$, which no rule of Kontsevich and Zagier produces
(Section~\ref{sec:intro});
it is the obstruction of \cite[Remark~15]{Ayo14}, which is why the period
conjecture is stated over $\overline{\mathbb Q}$ and why the generalized and relative forms \cite[\S23.4]{And04},
\cite[Remark~24]{Ayo14}, \cite[Th\'eor\`eme~1.8 and Remarque~1.9]{Ayo15}
account for the base.

Fix a $(q-1)$-th root $c_0$ of $(-\theta)^{-q}$ and let
\[
  \Omega(t)=c_0\prod_{i\ge1}\Bigl(1-\frac{t}{\theta^{q^i}}\Bigr),
\]
an entire function, a unit of $\TT$, with $\Omega^{(-1)}=(t-\theta)\Omega$:
indeed $\Omega^{(-1)}=c_0^{1/q}(1-t/\theta)\prod_{i\ge1}(1-t/\theta^{q^i})$ and
$c_0^{1/q-1}(1-t/\theta)=t-\theta$ because $c_0^{(q-1)/q}=(-\theta)^{-1}$.  So
$\Phi=t-\theta$ (the Carlitz motive) is a generator of $\sT$ with frame
$\Omega$ \cite[\S3.1.2]{ABP04}.

\begin{proposition}\label{thm:carlitz}
Let $u=\Omega(\theta)$ and let $K$ be the algebraic closure of $\kbar(u)$ in
$\Ci$.  Then $u$ is transcendental over $\kbar$, and in the formal-period
algebra $\cP_K$ of all regular Frobenius modules over $K$ at $\infty$, the
formal period $Z=[B_{t-\theta},1,\Omega]$ satisfies $Z-u\ne0$ and
$\per_\infty(Z-u)=0$.  The module $B'=u^{q-1}(t-\theta^q)$ over $K$, whose
coefficients generate $K$ algebraically over $\kbar$, has the Betti vector
$g'=u^{-1}\Omega$, and $Z'=[B',1,g']$ satisfies $Z'-1\ne0$ and
$\per_\infty(Z'-1)=0$.
\end{proposition}

\begin{proof}
$\Omega$ is transcendental over $\Ci(t)$: in a relation
$\sum_{j\le n}c_j\Omega^j=0$ with polynomial $c_j$ and $n$ minimal,
$c_0\ne0$, and evaluating at the zeros $\theta^{q^i}$ of $\Omega$ gives
$c_0(\theta^{q^i})=0$ for all $i\ge1$, so $c_0=0$, a contradiction.  Let
$G_0=(\Omega,\Omega^{-1})$, a packet over any $K\supseteq\kbar$, with
$\Omega^{-1}$ the Betti vector of the dual.  Over $K(t)$ the ideal of
relations of $(\Omega,\Omega^{-1})$ is generated by $ZW-1$, because
$K(t)[Z,Z^{-1}]\to K(t)(\Omega)$ is injective.  An integral relation
$f\in\cO_0[Z,W]$ is $(ZW-1)h$ with $h\in K(t)[Z,W]$, and $h$ has coefficients in
$\cO_0$ by Gauss's lemma, since $ZW-1$ has the unit coefficient $-1$.  Hence
$R(G_0)=K[Z,W]/(ZW-1)$.  Over $\kbar$, Proposition~\ref{prop:ABP} shows that
$\per_\infty$ is injective on $\kbar[Z,W]/(ZW-1)$, so $u=\per_\infty(Z)$ is
transcendental over $\kbar$ (Lemma~\ref{lem:frames}).  Over $K$, $Z-u$ is
nonzero in $K[Z,W]/(ZW-1)$, hence in $\cP_K$ by Theorem~\ref{thm:colimit},
and $\per_\infty(Z-u)=u-u=0$.

For the second statement, $u\in K^\times$, $\kbar(u^{q-1})\subseteq\kbar(u)$
is algebraic, and $B'$ is regular since $\theta^q$ is not an $a_i$.  The
scalar $H=u^{-1}$ is a morphism $B_{t-\theta}\to B'$:
$u^{-1}(t-\theta^q)=u^{q-1}(t-\theta^q)\,\tau(u^{-1})$.  So $g'=H\Omega$ is a
Betti vector of $B'$ and $Z'=u^{-1}Z$ by (P2); thus $Z'-1=u^{-1}(Z-u)\ne0$,
and $\per_\infty(Z'-1)=0$.
\end{proof}

\section{The incidence formula, and algebraic coefficients at every place}
\label{sec:incidence}

\subsection{Families and continuation}
\label{subsec:families}

Let $S\subseteq\mathbb A^e$ be an irreducible affine variety over $\kbar$, let
$q_1,\dots,q_l\in\kbar[s_1,\dots,s_e]$ generate its ideal, and let
$B(s,t)\in\GL_r(\kbar(S)(t))$.  We write each entry of $B$ and of $B^{-1}$ as
$P/Q$ with $P,Q\in\kbar[s,t]$ whose images in $\kbar(S)[t]$ are coprime.  For
$x\in S(\Cw)$ at which none of these denominators $Q(x,t)$ is the zero
polynomial, write $B_x=B(x,t)$; we say that $x$ is \emph{good} if $B_x$ and
$B_x^{-1}$ are regular at every $a_i$, $i\ge0$.  We use the coefficient
Frobenius on parameters as well: $\tau(B_s)=B^{\tau}(s^q,t)$, where $B^\tau$
has its coefficients in $\kbar$ raised to the $q$-th power.

Let $c=(c_1,\dots,c_f)$ be the coefficients, in $\kbar$, of these polynomials
$P$ and $Q$ and of the $q_j$; so $B$, $B^{-1}$ and the $q_j$ are rational over
$\Fq$ in $c$, $s$ and $t$.  For $x\in S(\Cw)$ let $X^\circ_x$ be the locus over
$\Fbar$ of the tuple $(\theta,c,x)$, and put
\[
  S_x=\{s\in\Cw^e:\ (\theta,c,s)\in X^\circ_x(\Cw)\}.
\]
Each $q_j$, written over $\Fq$ in $c$ and $s$, vanishes at $(\theta,c,x)$,
hence on $X^\circ_x$; so $S_x\subseteq S(\Cw)$.  We say that $x$ is
\emph{generic over $\kbar$ on $S$} if every polynomial over $\kbar$ that
vanishes at $x$ vanishes on $S$.  Then $S_x=S(\Cw)$: a polynomial over $\Fbar$
vanishing at $(\theta,c,x)$ becomes, after substituting $\theta$ and $c$, a
polynomial over $\kbar$ vanishing at $x$, hence on $S$.  If $S$ is a point,
then $S_x=S(\Cw)=\{x\}$.  For a complete field $L\subseteq\Cw$ we write
$T_n(L)=L\langle X_1,\dots,X_n\rangle$ for the Tate algebra of power series over
$L$ converging on the closed unit polydisc.

\begin{lemma}[continuation; see {\cite[Lemma~6.5]{FGT}}]\label{lem:continuation}
Let $x\in S(\Cw)$ be good, $\gamma\in\cB_w(B_x)$, and $r$ a seed for $\gamma$
in $\kbar(t)^r$.
\begin{enumerate}[label=(\alph*)]
\item There is $\rho>0$ such that on $N=\{s\in S_x:\|s-x\|\le\rho\}$ every
point $s$ is good, $r$ is a seed for a unique $\gamma_s\in\cB_w(B_s)$, the map
$s\mapsto\gamma_s$ is continuous for the Gauss norm with $\gamma_x=\gamma$,
and $s\mapsto\per_w(\gamma_s)$ is analytic on $N$.
\item Suppose that $x$ is generic over $\kbar$ on $S$.  There is
$\rho'\in(0,\rho]$ with the following property.  Let
$N_0=\{s\in\Cw^e:\|s-z\|\le|\lambda|\}$ be an affinoid polydisc containing $x$,
with $z$ and $\lambda$ algebraic over $k_w$ and $0<|\lambda|\le\rho'$, and
let $L$ be a finite extension of $k_w$ containing $c$, $z$, $\lambda$ and the
coefficients of $r$.  Let $\cA$ be the $L$-affinoid algebra of $S\cap N_0$,
the quotient of $T_e(L)$, in the coordinates $X_j=(s_j-z_j)/\lambda$, by the
ideal generated by the $q_j$, and let $\cA_{\mathrm{red}}$ be its reduction.
Then each coordinate of $s\mapsto\per_w(\gamma_s)$ on $S(\Cw)\cap N_0$ is
given by an element of $\cA_{\mathrm{red}}$: at the coordinates $X(s)$ of
each $s\in S(\Cw)\cap N_0$, every lift of this element to $T_e(L)$ takes the
value of that coordinate of $\per_w(\gamma_s)$.  In particular each
coordinate is the restriction to $S(\Cw)\cap N_0$ of an element of $T_e(L)$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{The setting of \cite[\S6.4]{FGT}.}  For a tuple $\xi'=(\theta',c',s')$
let $\Phi(\xi',t)$ be the matrix of the chosen representatives $P/Q$ of the
entries of $B^{-1}$, with $c'$ in place of $c$; it is rational over $\Fq$ in
$\xi'$ and $t$.  Put $\xi_s=(\theta,c,s)$ and $\xi_0=\xi_x$.  Then
$\Phi(\xi_s,t)=B_s^{-1}$ for $s\in S(\Cw)$ at which no denominator vanishes
identically, and $\gamma$ satisfies $\tau\gamma=\Phi(\xi_0,t)\gamma$, with
$\Phi(\xi_0,t)$ and its inverse regular at every $a_i$ because $x$ is good.  This
is the setting of \cite[\S6.4]{FGT} with the field $\mathbb F=\Fq$ of $q$ elements,
$C=\mathbb P^1$, marking $a=\theta$, $\sigma=\tau$, the place $w$, the tuple
$\xi_0$, whose locus over $\Fbar$ is $X^\circ_x$, and the Gauss branch
$\gamma$.  The output coordinates of that setting play no role in
\cite[Lemma~6.5]{FGT}, and its assertions concern Gauss norms on $\Cw(t)$ and
values at the points $a_i$, which do not depend on the affine chart of
$\mathbb P^1$.  (At $w=\infty$ its proof is \cite[Lemma~E.4]{FGT}, applied with
the regular parameter presentation of \cite[Lemma~E.3]{FGT}; at a finite place
the proof first transports the system to $\Ci$ by \cite[Lemma~6.3]{FGT}.)
\cite[Lemma~6.5]{FGT} gives $\rho_1>0$ and $K\ge1$ such that, with
$\kappa=K^{-1/(q-1)}$ and
$U=\{\xi'\in X^\circ_x(\Cw):\|\xi'-\xi_0\|\le\rho_1\}$:
\begin{enumerate}[label=(\roman*)]
\item for $\xi'\in U$ the matrices $\Phi(\xi',t)^{\pm1}$ are defined and
regular at every $a_i$, $\|\Phi(\xi',t)^{-1}\|\le K$, and
$|\Phi(\xi',a_i)^{-1}|\le K$ for all $i\ge0$;
\item for $\xi'\in U$ there is $g_{\xi'}\in\cG^r$ with
$\tau g_{\xi'}=\Phi(\xi',t)g_{\xi'}$, $g_{\xi_0}=\gamma$ and
$\|g_{\xi'}-\gamma\|<\kappa$; and for every $R\in\Cw(t)^r$ with
$\|R-\gamma\|<\kappa$ and every $i\ge0$ the limit
$g_{\xi',i}=\lim_{j\to\infty}\bigl((\Phi(\xi',t)^{-1}\tau)^jR\bigr)(a_i)$
exists and does not depend on $R$;
\item $g_{\xi',i}=\Phi(\xi',a_i)^{-1}\,g_{\xi',i+1}^{[q]}$ for $i\ge0$;
\item the $g_{\xi',i}$ are analytic functions of $\xi'$ on $U$.
\end{enumerate}
Shrinking $\rho_1$, we may also assume that for $\|s-x\|\le\rho_1$ no
denominator $Q(s,t)$ is the zero polynomial, that $\|B_s\|=\|B_x\|$, and that
$s\mapsto B_s$ is continuous for the Gauss norm: the coefficients of the
polynomials $P(s,t)$ and $Q(s,t)$ in $t$ are polynomials in $s$, and the Gauss
norm of a polynomial in $t$ is the largest absolute value of its
coefficients, which is locally constant where it is not zero.  Put
$M=\max(1,\|B_x\|)$; by~(i), $M\le K$, so $\kappa\le M^{-1/(q-1)}$.

(a) Take $\rho=\rho_1$ and let $s\in N$.  Then $\xi_s\in U$, because
$\|\xi_s-\xi_0\|=\|s-x\|$, and $B_s=\Phi(\xi_s,t)^{-1}$, because the identity
$BB^{-1}=1$ between the chosen representatives holds on $S$.  By~(i), $s$ is
good.  Put $\gamma_s=g_{\xi_s}$.  By~(ii), $\gamma_s\in\cB_w(B_s)$,
$\gamma_x=\gamma$, and
$\|r-\gamma_s\|\le\max(\|r-\gamma\|,\|\gamma-\gamma_s\|)<M^{-1/(q-1)}$, so $r$ is
a seed for $\gamma_s$, as $M_{B_s}=M$.  If $r$ is also a seed for
$\gamma'_s\in\cB_w(B_s)$, then $\gamma_s-\gamma'_s\in\cB_w(B_s)$ has norm less
than $\|B_s\|^{-1/(q-1)}$, and it vanishes by Lemma~\ref{lem:threshold}.  For
continuity let $s,s'\in N$ and $h=\gamma_s-\gamma_{s'}$.  Then
$\|h\|<\kappa\le M^{-1/(q-1)}$ and $h=B_s\tau h+(B_s-B_{s'})\tau\gamma_{s'}$.  If
$\|h\|$ exceeded $\|(B_s-B_{s'})\tau\gamma_{s'}\|$, then $h\ne0$ and
$\|h\|\le\|B_s\tau h\|\le M\|h\|^q$, so $\|h\|\ge M^{-1/(q-1)}$, which is false.
Hence $\|\gamma_s-\gamma_{s'}\|\le\|B_s-B_{s'}\|\,\|\gamma_{s'}\|^q$, where
$\|\gamma_{s'}\|\le\max(\|r\|,M^{-1/(q-1)})$; so $s\mapsto\gamma_s$ is
continuous.  Finally choose a seed $r'\in\kbar(t)^r$ for $\gamma$ with
$\|r'-\gamma\|<\kappa$ (Section~\ref{sec:evaluation}).  For $s\in N$ it is a
seed for $\gamma_s$, since $\|r'-\gamma_s\|<\kappa$, so by
Proposition~\ref{prop:evaluation}(b),(d)
$y_i(\gamma_s)=\lim_j\bigl((B_s\tau)^jr'\bigr)(a_i)$ for all large $i$, and
by~(ii) this limit is $g_{\xi_s,i}$.  Both families satisfy the recursion of
Proposition~\ref{prop:evaluation}(c), the second by~(iii); so
$y_i(\gamma_s)=g_{\xi_s,i}$ for every $i\ge0$.  In particular
$\per_w(\gamma_s)=g_{\xi_s,0}$, which is analytic on $N$ by~(iv).

(b) Now let $x$ be generic over $\kbar$ on $S$, so that $S_x=S(\Cw)$ and
$N=\{s\in S(\Cw):\|s-x\|\le\rho\}$.  Evaluation at $x$ embeds $\kbar[S]$, hence
$\kbar(S)$, into $\Cw$.  Applying it to a relation $AP+A'Q=1$ in $\kbar(S)[t]$,
for a representative $P/Q$, shows that $P(x,t)$ and $Q(x,t)$ are coprime; as
$x$ is good, $Q(x,a_i)\ne0$ for every $i\ge0$.  By Lemma~\ref{lem:orbit-limit},
$|Q(x,a_i)|\to\|Q(x,t)\|>0$, so $\delta=\min_Q\inf_i|Q(x,a_i)|>0$, the minimum
being over the finitely many denominators.  Since $|a_i|\le\max(1,|\theta|)$
for all $i$, there is $C\ge1$ with $|F(s,a_i)-F(x,a_i)|\le C\|s-x\|$ for all
$i\ge0$, all $s$ with $\|s-x\|\le1$, and every $F$ among the $P$ and $Q$.  For
$\|s-x\|<\min(1,\delta/C)$ we get $|Q(s,a_i)|=|Q(x,a_i)|\ge\delta$ for all $i$, and
hence a constant $C'$, independent of $i$ and $s$, with
\[
  |B_s(a_i)|\le C',\qquad |B_s(a_i)-B_x(a_i)|\le C'\|s-x\|\qquad(i\ge0).
\]

\emph{Uniform estimates.}  Put $e_s=B_s\tau r-r$.  As in the proof of
Proposition~\ref{prop:evaluation}(b), $\|e_x\|\le\|r-\gamma\|<M^{-1/(q-1)}$, so
there are $M'>M$ and $\eta'$ with $\|e_x\|<\eta'<M'^{-1/(q-1)}$.  By
Lemma~\ref{lem:orbit-limit}, applied to the entries of $B_x$, $e_x$ and $r$,
there is $i_1$ such that for $j\ge i_1$ the vector $r$ is regular at $a_j$,
$|B_x(a_j)|<M'$ and $|e_x(a_j)|<\eta'$; and $|r(a_j)|\le R$ for $j\ge i_1$, for
some $R\ge1$.  Since $e_s(a_j)-e_x(a_j)=(B_s(a_j)-B_x(a_j))\,r(a_{j+1})^{[q]}$,
there is $\rho'\in(0,\rho]$ with $\rho'<\min(1,\delta/C)$ such that
\[
  |B_s(a_j)|\le M'\quad\text{and}\quad|e_s(a_j)|\le\eta'\qquad
  (j\ge i_1,\ s\in S(\Cw),\ \|s-x\|\le\rho').
\]
For such $s$ and $j\ge i_1$, the computation in the proof of
Proposition~\ref{prop:evaluation}(b) gives, with $r_n(s)=(B_s\tau)^nr$ and
$\rho''=M'^{-1/(q-1)}$,
\[
  |r_{n+1}(s)(a_j)-r_n(s)(a_j)|\le\rho''(\eta'/\rho'')^{q^n}\qquad(n\ge0).
\]
So for each $j\ge i_1$ the values $r_n(s)(a_j)$ converge uniformly in $s$.  The
limits satisfy the recursion of Proposition~\ref{prop:evaluation}(c) for
$j\ge i_1$, and they equal $y_j(\gamma_s)$ for all large $j$
(Proposition~\ref{prop:evaluation}(b),(d), $r$ being a seed for $\gamma_s$);
hence they equal $y_j(\gamma_s)$ for every $j\ge i_1$.  Now
\[
  \per_w(\gamma_s)=B_s(a_0)\,B_s(a_1)^{[q]}\cdots
  B_s(a_{i_1-1})^{[q^{i_1-1}]}\,y_{i_1}(\gamma_s)^{[q^{i_1}]}
\]
by Proposition~\ref{prop:evaluation}(c), and $r_{n+i_1}(s)(\theta)$ is the same
product with $r_n(s)(a_{i_1})$ in place of $y_{i_1}(\gamma_s)$.  The factors are
bounded by $C'$, so $r_{n+i_1}(s)(\theta)\to\per_w(\gamma_s)$ uniformly for
$\|s-x\|\le\rho'$.

\emph{The affinoid algebra.}  For $m\ge i_1$,
\[
  r_m(s)(\theta)=B_s(a_0)\,B_s(a_1)^{[q]}\cdots
  B_s(a_{m-1})^{[q^{m-1}]}\,r(a_m)^{[q^m]} .
\]
The entries of $B_s(a_l)^{[q^l]}$ are $P(s,a_l)^{q^l}/Q(s,a_l)^{q^l}$, and
$F(s,a_l)^{q^l}=F^{(l)}(s^{q^l},\theta)$, where $F^{(l)}$ has the coefficients
of $F$ raised to the $q^l$-th power; these lie in $L$, and so does
$r(a_m)^{[q^m]}$.  So $r_m(s)(\theta)$ is a vector of rational functions of $s$
over $L$ whose denominators vanish at no $s$ with $\|s-x\|\le\rho'$.  Let $N_0$,
$L$ and $\cA$ be as in~(b); since $x\in N_0$ and $|\lambda|\le\rho'$, $N_0$ is the
set of $s$ with $\|s-x\|\le|\lambda|$.  Every maximal ideal of $T_e(L)$ is the
kernel of evaluation at a point of the closed unit polydisc with coordinates
algebraic over $L$ \cite[7.1.1, Proposition~1]{BGR84}, so every maximal ideal
of $\cA$ is that of a point of $S(\Cw)\cap N_0$.  Hence an element of $L[s]$
that vanishes at no point of $S(\Cw)\cap N_0$ is a unit of $\cA$, and a
rational function over $L$ whose denominator vanishes at no such point is an
element of $\cA$ with the same values there.  So the $r_m(\cdot)(\theta)$ give
elements $G_m$ of $\cA^r$ whose values converge uniformly on
$S(\Cw)\cap N_0$.  Their images in $\cA_{\mathrm{red}}$ are Cauchy for the
supremum norm over the maximal ideals, which on the reduced algebra
$\cA_{\mathrm{red}}$ is a complete norm, equivalent to every complete
$L$-algebra norm, in particular to the residue norm $|\cdot|_\alpha$ of
$\alpha\colon T_e(L)\to\cA_{\mathrm{red}}$ \cite[6.1.1, Proposition~3, and
6.2.4, Theorem~1]{BGR84}; let $G$ be their limit.  For
$s\in S(\Cw)\cap N_0$ and $F\in\cA_{\mathrm{red}}$, all lifts of $F$ to
$T_e(L)$ have the same value $F(s)$ at $X(s)$, since the elements of
$\ker\alpha$ have a power in the ideal of the $q_j$; and $|F(s)|\le|F|_\alpha$,
since $\|X(s)\|\le1$.  Hence $G(s)=\lim_mG_m(s)=\per_w(\gamma_s)$ for every
$s\in S(\Cw)\cap N_0$, which proves~(b).
\end{proof}

\subsection{The incidence formula}

Let $S\subseteq\mathbb A^e$, $B(s,t)$, the constants $c$ and the sets $S_x$
be as in Section~\ref{subsec:families}.  Let $\xi$ be the tuple consisting of the marking $\theta$, the
constants $c$, the coordinates of a good point $x\in S(\Cw)$, and the
observation $y=\per_w(\gamma)$ of a Betti vector $\gamma\in\cB_w(B_x)$.  Let
$X$ be the irreducible locus of $\xi$ over $\Fbar$, $m=\dim X$, and
$D=\trdeg_{\Cw(t)}\Cw(t)(\gamma)$.  (The Zariski closure of $\xi$ over $\Fq$
has the same dimension and the same germ at $\xi$, because every irreducible
component over $\Fbar$ through $\xi$ contains the locus of $\xi$.)  Let $X_\theta$ be the fibre of $X$ over the
value $\theta$ of the marking coordinate.  The constants $c_j$ are algebraic
over $\Fq(\theta)$, so on $X_\theta$ their coordinates are constant near
$\xi$.  The projection of $X$ to the coordinates $(\theta,c,s)$ lies in the
locus $X^\circ_x$ of $(\theta,c,x)$, so the parameter coordinates $s'$ of a
point $\xi'$ of $X_\theta$ near $\xi$ lie in $S_x$, near $x$, and the matrix
at $\xi'$ is $B_{s'}$.  For such $\xi'$ with $s'$
in the neighbourhood $N$ of Lemma~\ref{lem:continuation}(a), put
$E(\xi')=y(\xi')-\per_w(\gamma_{s'})$, and let
$\cI=\{\xi'\in X_\theta^{\mathrm{an}}:E(\xi')=0\}$ near $\xi$.

\begin{theorem}[the incidence formula; {\cite[Theorem~B, \S6.4; proved in
\S6.5]{FGT}} for finite $w$; {\cite[Theorem~A, \S4.2; proved in
Appendix~E]{FGT}} for $w=\infty$]
\label{thm:incidence}
Every local irreducible component of $\cI$ through $\xi$ has dimension
$m-1-D$.  In particular, with $p_0=\dim_\xi\cI$,
\[
  m=1+D+p_0 .
\]
\end{theorem}

For finite $w$ this is \cite[Theorem~B]{FGT} with the field $\mathbb F=\Fq$ of $q$
elements, $C=\mathbb P^1$ in the $t$-chart, which contains the centre of $w$, marking
$a=\theta$, $\sigma=\tau$ and $\Phi=B^{-1}$; its coherent values
$g_{\xi',i}$ \cite[(6.2)]{FGT} are the values $y_i(\gamma_{s'})$, as in the
proof of Lemma~\ref{lem:continuation}(a): for seeds in $\kbar(t)^r$ close
enough to $\gamma$ both are limits at $a_i$, for all large $i$, of the
iterates $(B_{s'}\tau)^Nr$ (Proposition~\ref{prop:evaluation}(b),(d) and
\cite[Lemma~6.5(2)]{FGT}), and both satisfy the recursion of
Proposition~\ref{prop:evaluation}(c) \cite[Lemma~6.5(3)]{FGT}.  At $w=\infty$
the centre of the place is not in the $t$-chart, and we use
\cite[Theorem~A]{FGT}, which is stated in any affine chart containing the
$a_i$; by \cite[Remark~6.2(2)]{FGT} its formula (4.3) is (6.3) at $\infty$,
and its local continuation \cite[Definition~4.2]{FGT} has the same values:
they are the limits at the $a_i$ of the iterates $(B_{s'}\tau)^NH$ of a seed
$H$ close to $\gamma$, which is also a seed in the sense of
Section~\ref{sec:evaluation}, so Proposition~\ref{prop:evaluation}(b),(d)
applies.  The locus of \cite[Theorem~A]{FGT} is taken over $\Fq$; by the remark
above it has the same dimension and germ at $\xi$ as $X$.

\subsection{Algebraic coefficients}

\begin{theorem}\label{thm:algebraic}
For every place $w$ of $k$, the evaluation map
$\per_w\colon\cP_{\kbar}(\sC(\kbar),w)\to\Cw$ is injective.
\end{theorem}

\begin{proof}
By Corollary~\ref{cor:kernel-prime} it suffices to show
$\trdeg_{\kbar}\kbar(\per_w(g))=D(g)$ for every packet $g$ over $\kbar$.  Apply
Theorem~\ref{thm:incidence} with $S=\mathbb A^0$ a point (so that $x$ is
the empty tuple) and $B=B_{V_g}$, so that $\xi$
consists of $\theta$, constants $c\in\kbar$ and $y=\per_w(g)$.  The constants
are algebraic over $\Fq(\theta)$, so $m=1+\trdeg_{\kbar}\kbar(y)$.  Each $c_j$
is a root of a polynomial $F_j(\theta,C)$ over $\Fq$ whose leading coefficient
in $C$ does not vanish at $\theta$, and $F_j$ vanishes on $X$; so on
$X_\theta$ the coordinate of $c_j$ takes finitely many values and is constant
near $\xi$.  Near $\xi$ the matrix, hence the branch, is therefore that of
$\xi$, $E(\xi')=y(\xi')-y$, and $\cI=\{\xi\}$ near $\xi$.  So $p_0=0$ and
$\trdeg_{\kbar}\kbar(y)=m-1=D(g)$.
\end{proof}

At $w=\infty$, since $\sT\subseteq\sC(\kbar)$, Theorem~\ref{thm:colimit}
identifies $\cP_{\kbar}(\sT,\infty)$ with the union of the packet algebras of
packets in $\sT$, a subalgebra of $\cP_{\kbar}(\sC(\kbar),\infty)$; so
Theorem~\ref{thm:algebraic} contains Proposition~\ref{prop:ABP}, by a
different proof.  At a finite place the packets are
arbitrary Betti vectors in the Gauss completion; they need not form a full
basis of solutions, and the theorem says nothing about fullness.

\section{Transcendental coefficients: a finite presentation}
\label{sec:relative}

In this section $K\subseteq\Cw$ is algebraically closed, contains $\kbar$, and
has finite transcendence degree $d$ over $\kbar$; $\cP_K=\cP_K(\sC(K),w)$.  For
a packet $g$ over $K$ put $P_g=\ker(\per_w|_{R(g)})$, $\delta_g=\height P_g$ and
$r_g=\trdeg_KK(\per_w(g))$.

\subsection{Coefficient models and the defect}

A \emph{coefficient model} is a pair $(S,x)$ of a smooth irreducible affine
variety $S\subseteq\mathbb A^e$ over $\kbar$ of dimension $d$ and a point
$x\in S(K)$ such that $f\mapsto f(x)$ embeds $\kbar(S)$ into $K$ and $K$ is
algebraic over $\kbar(x)$.  A packet $g$ is \emph{defined on} $(S,x)$ if
$B_{V_g}=B(x,t)$ for some $B\in\GL(\kbar(S)(t))$ whose coefficients are
regular at $x$.  Since $x$ is generic over $\kbar$, it lies in every nonempty
open subset of $S$ defined over $\kbar$, and a rational identity over $\kbar$
in $x$ and $x^q$ that holds at $x$ holds on all of $S$.

\begin{lemma}\label{lem:model}
For every finite subset $\Sigma\subset K$ there is a coefficient model
$(S,x)$ with $\Sigma\subseteq\kbar(x)$.  If $(S,x)$ is a model and $\Sigma$ is
finite, there is a model $(S',x')$ with $\Sigma\subseteq\kbar(x')$ and a
morphism $\pi\colon S'\to S$ over $\kbar$, finite onto an open subset, with
$\pi(x')=x$.
\end{lemma}

\begin{proof}
Let $u_1,\dots,u_d$ be a transcendence basis of $K/\kbar$, contained in
$\kbar(x)$ in the second case.  The point $x'=(u,\Sigma)$, or $(x,\Sigma)$,
has a Zariski closure over $\kbar$ of dimension $d$, whose smooth locus is a
dense open set because $\kbar$ is perfect; an affine open subset containing
the generic point $x'$ is the model.  In the second case the projection to
the coordinates of $x$ is generically finite, and finite over an open
subset.
\end{proof}

\begin{proposition}[the defect formula]\label{prop:defect}
Let $g$ be a packet defined on a model $(S,x)$, and let $\xi$, $X$, $m$ and
$\cI$ be as in Theorem~\ref{thm:incidence} for $B$, $x$ and $\gamma=g$; put
$p_g=\dim_\xi\cI$.  Then $m=1+d+r_g$ and
\[
  \delta_g=D(g)-r_g=d-p_g .
\]
In particular $0\le\delta_g\le d$.
\end{proposition}

\begin{proof}
The constants $c$ are algebraic over $\Fq(\theta)$ and $K$ is algebraic over
$\kbar(x)$, so
\[
  m=\trdeg_{\Fq}\Fq(\theta,x,y)=1+\trdeg_{\kbar}\kbar(x)
  +\trdeg_{\kbar(x)}\kbar(x)(y)=1+d+r_g .
\]
Theorem~\ref{thm:incidence} gives
$m=1+D(g)+p_g$, and Corollary~\ref{cor:kernel-prime} gives
$\delta_g=D(g)-r_g$.
\end{proof}

Put
\[
  h=\max_g\delta_g\le d,
\]
the maximum over all packets over $K$; it is attained, since the values are
integers in $[0,d]$.

\subsection{Coefficient presentations}

\begin{definition}\label{def:presentation}
A \emph{coefficient presentation of length $j$} consists of a model $(S,x)$, a
packet $g$ defined on it with continuation $y(s)=\per_w(g_s)$ for $s$ near $x$
(Lemma~\ref{lem:continuation}), polynomials $f_1,\dots,f_j\in\kbar(S)[Y]$ and
functions $b_1,\dots,b_{d-j}\in\kbar(S)$, all with coefficients regular at $x$,
such that $x$ is an isolated point of the analytic set
\begin{equation}\label{eq:presentation}
  \{s\ \text{near}\ x:\ f_i(s,y(s))=0\ (i\le j),\ \ b_l(s)=b_l(x)\
  (l\le d-j)\}.
\end{equation}
No condition on derivatives is imposed.  Its \emph{formal equations} are the
images $\hat f_i$ of $f_i(x,Z)\in K[Z]$ in $R(g)\subseteq\cP_K$.
\end{definition}

Since $f_i(x,y(x))=0$, each $\hat f_i$ lies in $P_g$.

\begin{lemma}[spreading]\label{lem:spreading}
Let $g$ be a packet defined on a model $(S,x)$, and let $F_1,\dots,F_n\in K[Z]$
have zero image in $R(g)$.  There are a model $(S',x')$ and
$\pi\colon S'\to S$ as in Lemma~\ref{lem:model}, and polynomials
$\tilde F_\nu\in\kbar(S')[Z]$ with coefficients regular at $x'$ and
$\tilde F_\nu(x',Z)=F_\nu$, such that $\tilde F_\nu(s',y(\pi(s')))=0$ for all
$s'$ in a neighbourhood of $x'$.
\end{lemma}

\begin{proof}
By definition, for some degree $d'$, $F_\nu=\ell_\nu(\theta)z_{d'}(Z)$ with
$\ell_\nu\in\cO_0^{1\times N}$ and $\ell_\nu z=0$, where $z=z_{d'}(g)$ is a
Betti vector of $W=\bigoplus_{j\le d'}V_g^{\otimes j}$.  Let $U=U_z$ and let $P$, $P_U$, $H_Q$
and $B_Q$ be as in Lemma~\ref{lem:subobject}.  By Lemma~\ref{lem:model}
choose $(S',x')$ such that the coefficients of $\ell_\nu$, $P$ and $P^{-1}$
lie in $\kbar(x')$, and write $\ell_\nu(s',t)$, $P(s',t)$ for the
corresponding rational functions.  The identities
\[
  \text{the lower left block of }P^{-1}B_W\tau(P)\text{ vanishes},\qquad
  \ell_\nu P_U=0,
\]
hold at $x'$ and are rational identities over $\kbar$ in $x'$ and $x'^q$, so
they hold at every $s'$ where defined.  For $s'$ near $x'$ let
$z_{s'}=z_{d'}(g_{\pi(s')})$, a Betti vector of $W_{s'}$.  Then
$H_Q(s')z_{s'}$ is a Betti vector of $B_Q(s')$, it vanishes at $s'=x'$, its
Gauss norm is continuous in $s'$ (Lemma~\ref{lem:continuation}(a)), and
$\|B_Q(s')\|$ is bounded near $x'$; so by Lemma~\ref{lem:threshold} it
vanishes near $x'$.  Hence $z_{s'}$ lies in the span of the columns of
$P_U(s')$, and $\ell_\nu(s')z_{s'}=0$.  Since $\ell_\nu(s',t)$ is regular at
$t=\theta$ for $s'$ near $x'$, Proposition~\ref{prop:vanishing}(a) gives
$\ell_\nu(s',\theta)z_{d'}(y(\pi(s')))=0$.  Put
$\tilde F_\nu=\ell_\nu(s',\theta)z_{d'}(Z)$.
\end{proof}

\begin{lemma}[the height bound]\label{lem:height}
Let $(S,x,g,f,b)$ be a coefficient presentation of length $j$, let $g'$ be a
packet over $K$, $R'=R(g,g')$ and $P'=\ker(\per_w|_{R'})$.  Every prime $Q$ of
$R'$ with $(\hat f_1,\dots,\hat f_j)\subseteq Q\subseteq P'$ has
$\height Q\ge j$.
\end{lemma}

\begin{proof}
Put $D'=\dim R'=D(g,g')$ and $c=\height Q$.

\emph{Step 1 (models).}  Let $F_1,\dots,F_n\in K[Z]$ generate the ideal
$\operatorname{sp}\cI(g,g')$ and $G_1,\dots,G_{n'}$ generate $Q$ modulo it.  By
Lemma~\ref{lem:model} choose a model $(S_1,x_1)$ with $\pi_1\colon S_1\to S$
on which $g'$, hence $(g,g')$, is defined; by the uniqueness in
Lemma~\ref{lem:continuation}(a) the continuation of $g$ in the family over
$S_1$ is $s_1\mapsto g_{\pi_1(s_1)}$.  Lemmas~\ref{lem:model}
and~\ref{lem:spreading}, applied to $(g,g')$ on $(S_1,x_1)$, give a model
$(S',x')$ with $\pi_2\colon S'\to S_1$; put $\pi=\pi_1\circ\pi_2$, finite onto
an open subset after shrinking, such that $g'$ is defined on $(S',x')$, the $G_\mu$ spread
to $\tilde G_\mu\in\kbar(S')[Z]$, and the $F_\nu$ spread to $\tilde F_\nu$
vanishing on the graph $\Gamma=\{(s',y(\pi(s')),y'(s'))\}$ near $x'$, where
$y'(s')=\per_w(g'_{s'})$.  Shrinking $S'$ (which keeps $x'$), we may assume
that all these polynomials have coefficients in $\kbar[S']$, and that
$\cA=\kbar[S'][Z]/(\tilde F_\nu)$ is flat over $\kbar[S']$ (generic flatness).
Its generic fibre $R'_0=\cA\otimes\kbar(S')$ satisfies
$R'_0\otimes_{\kbar(S')}K=R'$, since $\kbar(S')\cong\kbar(x')\subseteq K$ and
the $F_\nu$ generate; as $R'$ is geometrically integral of dimension $D'$
(Proposition~\ref{prop:structure}(3)) and $K$ contains an algebraic closure
of $\kbar(x')$, $R'_0$ is geometrically integral of dimension $D'$.  So
$\cT=\Spec\cA$ is integral of dimension $d+D'$, and its fibre over the
$\Cw$-point $x'$ is $\Spec(R'\otimes_K\Cw)$.

\emph{Step 2 (smoothness at the point).}  Let $\mathbf y=\per_w(g,g')$.  By
Proposition~\ref{prop:structure}(4) the fibre is smooth at $\mathbf y$; with
flatness, $\cT\to S'$ is smooth at $(x',\mathbf y)$, so
$\cT\otimes_{\kbar}\Cw$ is smooth of dimension $d+D'$ at that point.  The
graph $\Gamma$ lies in $\cT$ near the point (Step 1) and is a smooth analytic
germ of dimension $d$, the graph of an analytic map on the smooth
$d$-dimensional germ of $S'$ at $x'$ (Lemma~\ref{lem:continuation}(b), for
the packet $(g,g')$ on the model $(S',x')$).  So $\Gamma$ is cut out in the germ of
$\cT$ by $D'$ analytic functions.

\emph{Step 3 (the subvariety of $Q$).}  Let $Q_0\subseteq R'_0$ be the ideal
generated by the $\tilde G_\mu$; then $Q_0R'=Q$, $Q\cap R'_0=Q_0$, and
$R'_0/Q_0$ is geometrically integral of dimension $D'-c$, because
$(R'_0/Q_0)\otimes K=R'/Q$ is a domain of dimension $D'-c$.  Let $\cZ$ be the
closure in $\cT$ of $\Spec(R'_0/Q_0)$: an integral $\kbar$-variety of
dimension $e:=d+D'-c$, geometrically integral since $\kbar$ is algebraically
closed.  Its ideal maps into $Q\subseteq P'$ under specialization at $x'$, so
$(x',\mathbf y)\in\cZ(\Cw)$, and the analytic germ of $\cZ\otimes\Cw$ there has
dimension $e$: the local ring of $\cZ\otimes\Cw$ at this closed point has
dimension $e$ \cite[II, Exercise~3.20(a),(f)]{Har77}; its completion is that
of the analytic local ring \cite[Lemma~5.1.2(2)]{Con99}; and a noetherian
local ring and its completion have the same dimension \cite[(24.D)]{Mat80},
\cite[7.3.2, Proposition~8(ii)]{BGR84}.

\emph{Step 4 (the count).}  The polynomials $f_i(\pi(s'),Y)$ lie in $Q_0$
after shrinking, because $\hat f_i\in Q$, so they vanish on $\cZ$.  At a point
of $\cZ\cap\Gamma$ near $(x',\mathbf y)$ with $b_l(\pi(s'))=b_l(x)$ for all
$l$, the point $\pi(s')$ satisfies~\eqref{eq:presentation}, hence
$\pi(s')=x$, and $s'$ lies in the finite fibre $\pi^{-1}(x)$.  So the germ of
$\cZ$ cut by the $D'$ functions of Step 2 and the $d-j$ functions
$b_l\circ\pi-b_l(x)$ is zero-dimensional: on a small affinoid neighbourhood of
the point in $\cZ\otimes\Cw$ the point is their only common zero, and every
maximal ideal of the affinoid algebra is the ideal of a point
\cite[7.1.1, Proposition~1]{BGR84}; this algebra is a Jacobson ring
\cite[6.1.1, Proposition~3]{BGR84}, so the radical of the ideal $I$ that
these functions generate in it is the maximal ideal $\mathfrak m$ of the
point; hence the localization at $\mathfrak m$ modulo $I$ has dimension $0$,
and so has the local ring of the germ of $\cZ$ modulo $I$, which has the same
completion \cite[7.3.2, Proposition~3]{BGR84}.  By Krull's principal ideal
theorem in the local ring of the germ of $\cZ$, $e-D'-(d-j)\le0$, that is
$c\ge j$.
\end{proof}

\subsection{Maximal presentations}

\begin{theorem}\label{thm:presentation-length}
The integer $h=\max_g\delta_g$ is the maximum length of a coefficient
presentation.  In particular a coefficient presentation of length $h$ exists.
\end{theorem}

\begin{proof}
If a presentation of length $j$ has packet $g$, Lemma~\ref{lem:height} with
$g'$ empty and $Q=P_g$ gives $j\le\delta_g\le h$.

Conversely choose $g$ with $\delta_g=h$ and $p_1,\dots,p_n\in K[Z]$ generating
the ideal $J$ of $y=\per_w(g)$ in $K[Z]$.  By Lemmas~\ref{lem:model}
and~\ref{lem:spreading} choose a model $(S,x)$ on which $g$ is defined, the
$p_\nu$ spread to $\tilde p_\nu\in\kbar(S)[Z]$, and generators of
$\operatorname{sp}\cI(g)\subseteq J$ spread to polynomials vanishing on the
graph of $y(s)$ near $x$.  Let $Y\subseteq S\times\mathbb A^n$ be the Zariski
closure of $(x,y)$ over $\kbar$.  Its generic fibre over $S$ is defined by
$J\cap\kbar(x)[Z]$, which is generated by the spread polynomials, because they
generate $J$ over $K$; so after shrinking $S$, $Y$ is the zero set of the
spread polynomials, and near $x$ a point $(s,y(s))$ of the graph lies on $Y$
if and only if $\tilde p_\nu(s,y(s))=0$ for all $\nu$.

We identify this set with the incidence $\cI$ of
Proposition~\ref{prop:defect}.  Every polynomial over $\Fbar$ vanishing at $\xi$,
with $\theta$ and the constants substituted, vanishes at $(x,y)$, hence on
$Y$; so $Y$, with the marking and the constants adjoined, lies in $X_\theta$.
Both have dimension $d+r_g$ near $\xi$, and every irreducible component of
$X_\theta\otimes\kbar$ through $\xi$ is defined over $\kbar$, contains $(x,y)$,
hence contains $Y$, and so equals it.  Thus, near $x$,
$\cI\cong\{s:\tilde p_\nu(s,y(s))=0\ \forall\nu\}$, a germ of dimension
$p_g$.  Up to this point the choice $\delta_g=h$ has not been used, so this
identification holds for every packet $g$ and every model chosen in this
way.  Here $p_g=d-h$ by Proposition~\ref{prop:defect}.

Let $\cO$ be the local ring of the analytic germ of $S$ at $x$, a regular local
ring of dimension $d$, and $\mathfrak a$ the ideal generated by the
$\tilde p_\nu(s,y(s))$; then $\height\mathfrak a=d-\dim\cO/\mathfrak a=h$, where, as in
Step~3 of the proof of Lemma~\ref{lem:height}, the dimension of an analytic
germ is the Krull dimension of its analytic local ring, here
$\cO/\sqrt{\mathfrak a}$.  Choose
$\kbar$-linear combinations $f_1,\dots,f_h$ of the $\tilde p_\nu$ inductively:
if $(f_1,\dots,f_{i-1})$ has height $i-1<h$, its minimal primes all have
height $i-1$ (unmixedness in the regular ring $\cO$), none contains
$\mathfrak a$, and since $\kbar$ is infinite a linear combination outside all
of them exists; then $(f_1,\dots,f_i)$ has height $i$.  Next choose, in the
same way, $\kbar$-linear combinations $b_1,\dots,b_{d-h}$ of the coordinates of
$S\subseteq\mathbb A^e$ so that $(f_1,\dots,f_h,b_1-b_1(x),\dots,
b_{d-h}-b_{d-h}(x))$ has height $d$.  Then $x$ is isolated
in~\eqref{eq:presentation}, and this is a presentation of length $h$.
\end{proof}

\begin{theorem}[the finite coefficient presentation]\label{thm:presentation}
Let $(S,x,g_0,f,b)$ be a coefficient presentation of length $h$.  For every
packet $g'$ over $K$, the prime $\ker(\per_w|_{R(g_0,g')})$ has height $h$ and
is minimal over $(\hat f_1,\dots,\hat f_h)$.  Consequently
\[
  \ker(\per_w)=\cP_K\cap\sqrt{(\hat f_1,\dots,\hat f_h)\,\cP_K[\mathcal M^{-1}]},
  \qquad \mathcal M=\{s\in\cP_K:\per_w(s)\ne0\};
\]
equivalently, $R\in\cP_K$ has $\per_w(R)=0$ if and only if there are $m\ge1$,
$s\in\cP_K$ with $\per_w(s)\ne0$ and $A_1,\dots,A_h\in\cP_K$ with
\[
  sR^m=\sum_{i=1}^hA_i\hat f_i .
\]
\end{theorem}

\begin{proof}
Let $R'=R(g_0,g')$ and $P'=\ker(\per_w|_{R'})$; then $\height P'\le h$ by the
definition of $h$.  If $Q$ is a prime with $(\hat f)\subseteq Q\subsetneq P'$,
then $\height Q<\height P'\le h$, against Lemma~\ref{lem:height}.  So $P'$ is minimal
over $(\hat f)$, and $\height P'\ge h$ by Lemma~\ref{lem:height}.  In $R'_{P'}$ the
ideal $(\hat f)$ has radical $P'R'_{P'}$, so every $R\in P'$ satisfies
$sR^m\in(\hat f)R'$ for some $m\ge1$ and $s\notin P'$, that is
$\per_w(s)\ne0$.  Every element of $\cP_K$ lies in some $R(g_0,g')$
(Theorem~\ref{thm:colimit}).  Conversely $sR^m=\sum A_i\hat f_i$ gives
$\per_w(s)\per_w(R)^m=0$, since $\per_w(\hat f_i)=f_i(x,y(x))=0$.  The radical
form is the same statement in the domain $\cP_K$.
\end{proof}

The $h\le d$ equations are fixed once and serve for every packet over $K$,
however many modules are added.

\begin{remark}\label{rem:radical}
Both the radical and the localization are needed.  Let $w=\infty$, $u$, $K$
and $Z$ be as in Proposition~\ref{thm:carlitz}, so $d=1$, and take the model
$S=\mathbb A^1$, $x=u$, with the packet $G_0=(\Omega,\Omega^{-1})$, whose matrix
does not depend on $s$, so $y(s)=(u,u^{-1})$ is constant; below, $Y$ is the
coordinate of $\Omega$.  For $f=Y-s$, the point $s=u$ is isolated
in $\{u-s=0\}$: a presentation of length $1$, so $h=1$.  For $f=Y^p-s^p$ the
point $s=u$ is again isolated, and $\hat f=(Z-u)^p$; here $Z-u$ lies in
$\ker(\per_\infty)$ but not in $\cP_K\cap(\hat f)\,\cP_K[\mathcal M^{-1}]$, so the
radical cannot be omitted.  For $n>1$ prime to $p$ and $f=Y^n-s^n$, the point
$s=u$ is isolated, $\hat f=\prod_{\zeta^n=1}(Z-\zeta u)$, and $s(Z-u)=\hat f$
with $s=\prod_{\zeta\ne1}(Z-\zeta u)$, $\per_\infty(s)\neq0$; but
$Z-u\notin\sqrt{\hat f\,\cP_K}$, so the localization cannot be omitted.
\end{remark}

\begin{proof}[Proof of the two claims of Remark~\ref{rem:radical}]
By Proposition~\ref{thm:carlitz}, $\per_\infty(Z-u)=0$ and $Z-u\ne0$ in
$\cP_K$, which is a domain (Theorem~\ref{thm:colimit}).

\emph{The radical.}  Since $\cP_K$ is a domain, it embeds in
$\cP_K[\mathcal M^{-1}]$.  If $Z-u\in(\hat f)\,\cP_K[\mathcal M^{-1}]$, then
$s(Z-u)=A(Z-u)^p$ in $\cP_K$ for some $A\in\cP_K$ and $s\in\mathcal M$.
Cancelling $Z-u\ne0$ gives $s=A(Z-u)^{p-1}$, so
$\per_\infty(s)=\per_\infty(A)\cdot0^{p-1}=0$, which contradicts $s\in\mathcal M$.

\emph{The localization.}  Fix $\zeta\ne1$ with $\zeta^n=1$; there are $n$ such
roots of unity in $\Fbar\subseteq K$, since $p\nmid n$.  We show below that
$Z-\zeta u$ is not a unit of $\cP_K$.  Granting this, $Z-\zeta u$ lies in a
maximal ideal $\mathfrak Q$ of $\cP_K$.  Then $\mathfrak Q$ contains $\hat f$,
and it does not contain $Z-u$, for otherwise it would contain the unit
$(Z-u)-(Z-\zeta u)=(\zeta-1)u$; note that $u\neq0$, because $Z$ is a unit of
$\cP_K$.  Since $\sqrt{\hat f\,\cP_K}$ is the intersection of the primes
containing $\hat f$, $Z-u\notin\sqrt{\hat f\,\cP_K}$.

Suppose, to the contrary, that $Z-\zeta u$ is a unit of $\cP_K$.  By
Theorem~\ref{thm:colimit}, $\cP_K$ is the directed union of the subrings
$\iota_g(R(g))$, with injective transition maps, and $Z-\zeta u$ lies in
$\iota_{G_0}(R(G_0))$.  So there is a packet $g'=(G_0,g'')$ such that
$Z-\zeta u$ is a unit of $R(g')$, which we identify with $R_0(g')$ by
Lemma~\ref{lem:R0}.  Write $\bar Z$ for the image of the coordinate of $\Omega$
in $R_i(g')$, and $y_i=y_i(\Omega)$; thus
$y_0=\per_\infty(\Omega)=\Omega(\theta)=u$ (Lemma~\ref{lem:frames}).

\emph{(i) Units along the orbit.}  The block of $B_{V_{g'}}$ at the coordinate
of $\Omega$ is $B_{t-\theta}=t-\theta^q$, so the transport
$\bar\tau\colon R_{j+1}(g')\to R_j(g')$ of~\eqref{eq:transport} satisfies
$\bar\tau(\bar Z)=(a_j-\theta^q)^{-1}\bar Z$ and $\bar\tau(c)=c^q$ for $c\in K$.
(Here $a_j\ne\theta^q$, as in the proof of Proposition~\ref{thm:carlitz}.)  Hence the
composite $\bar\tau^i\colon R_i(g')\to R_0(g')$ is a ring isomorphism with
$\bar\tau^i(c)=c^{q^i}$ and $\bar\tau^i(\bar Z)=\beta_i^{-1}\bar Z$, where
$\beta_i=\prod_{j<i}(a_j-\theta^q)^{q^j}\in\kbar^\times$.  Iterating
Proposition~\ref{prop:evaluation}(c) gives $u=y_0=\beta_iy_i^{q^i}$.  So $y_i$
is the unique $q^i$-th root of $u/\beta_i\in K^\times$, and lies in
$K^\times$ because $K$ is algebraically closed.  Put
$c_i=\zeta^{1/q^i}y_i\in K^\times$.  Then
\[
  \bar\tau^i(\bar Z-c_i)=\beta_i^{-1}\bar Z-\zeta y_i^{q^i}
  =\beta_i^{-1}(\bar Z-\zeta u),
\]
a unit of $R_0(g')$.  Therefore $\bar Z-c_i$ is a unit of $R_i(g')$ for every
$i\ge0$.

\emph{(ii) One equation for the exceptional points.}  The rings
$A(G_0)=K[t][\Omega,\Omega^{-1}]\subseteq A(g')$ are domains.
$A(G_0)\cong K[t][Z,Z^{-1}]$, with $\Omega\mapsto Z$, by the proof of
Proposition~\ref{thm:carlitz}, and $A(g')$ is a finitely generated
$A(G_0)$-algebra.  By generic freeness \cite[Theorem~14.4]{Eis95} there is
$0\ne b\in A(G_0)$ such that $A(g')_b$ is a free $A(G_0)_b$-module; it is
nonzero, being a localization of a domain at a nonzero element.  View $b$ as a
Laurent polynomial $b(t,Z)$.  Suppose $b(a_i,c_i)\neq0$ for some $i$.  Let
$\mathfrak m\subset A(G_0)$ be the kernel of the $K$-algebra map
$t\mapsto a_i$, $\Omega\mapsto c_i$; then $b\notin\mathfrak m$ and
$A(G_0)_b/\mathfrak mA(G_0)_b=K$.  So
$A(g')_b/\mathfrak mA(g')_b=A(g')_b\otimes_{A(G_0)_b}K$ is a nonzero free
$K$-module, and $\mathfrak mA(g')\ne A(g')$.  As $t-a_i$ and $\Omega-c_i$ lie
in $\mathfrak m$, the element $\bar Z-c_i$ is not a unit of
$A(g')/(t-a_i)A(g')=R_i(g')$.  This contradicts~(i).  Hence $b(a_i,c_i)=0$ for
every $i\ge0$.

\emph{(iii) The contradiction.}  Since $\zeta\in\Fbar^\times$, there is $r\ge1$
with $\zeta^{q^r}=\zeta$, and then $\zeta^{1/q^i}=\zeta$ and $c_i=\zeta y_i$ for
every $i\in r\mathbb N$.  Write $b=\sum_{|k|\le N}b_k(t)Z^k$ and put
$G(t,Z)=Z^Nb(t,\zeta Z)\in K[t][Z]$, a nonzero polynomial.  Then
$G(a_i,y_i)=y_i^N\,b(a_i,c_i)=0$ for all $i\in r\mathbb N$.  But $\Omega$ is
transcendental over $\Ci(t)$ (proof of Proposition~\ref{thm:carlitz}), so
$G(t,\Omega)\ne0$ in $\cG$.  Proposition~\ref{prop:vanishing}(b), applied to the
regular module $B_{t-\theta}$ over $K$, its Betti vector $\Omega$ and
$G\in E[Z]$, then gives $G(a_i,y_i)\ne0$ for all large $i$, a contradiction.
So $Z-\zeta u$ is not a unit of $\cP_K$.
\end{proof}

\section{Explicit bases}
\label{sec:towers}

\begin{definition}\label{def:tower}
Elements $u_1,\dots,u_b\in\Cw$ (or an infinite sequence) form a
\emph{completion-independent tower} if each $u_i$ is transcendental over the
closure $L_{i-1}$ of $k_w(u_1,\dots,u_{i-1})$ in $\Cw$.
\end{definition}

The closure is that of the field generated, not of its algebraic closure.
If $L\supseteq k_w$ is a finite extension, the closure of
$L(u_1,\dots,u_{i-1})$ is finite over $L_{i-1}$, so a completion-independent
tower is also one over $L$.

\begin{lemma}\label{lem:dimension-drop}
Let $L_0$ be a finite extension of $k_w$, let $\mathcal X$ be the zero set of
finitely many analytic functions defined over $L_0$ on an affinoid polydisc
over $L_0$, and let $x\in\mathcal X(\Cw)$.  If $b$ of the coordinates of $x$
form a completion-independent tower, then $\dim_x\mathcal X\ge b$.
\end{lemma}

\begin{proof}
\emph{Conventions.}  For a complete field $L$ with $k_w\subseteq L\subseteq\Cw$
and $n\ge0$ let $T_n(L)=L\langle X_1,\dots,X_n\rangle$ be the Tate algebra, with
the Gauss norm $\|\sum c_\nu X^\nu\|=\max_\nu|c_\nu|$, and for $j\le n$ regard
$T_j(L)$ as the subalgebra of series in $X_1,\dots,X_j$.  We use: $T_n(L)$ is a
noetherian factorial domain \cite[5.2.6, Theorem~1]{BGR84}; its Gauss norm is
multiplicative \cite[5.1.2, Proposition~1]{BGR84}; $\dim T_n(L)=n$
\cite[6.1.2, Remark after Corollary~2]{BGR84}.  Write
$f=\sum_\nu g_\nu X_n^\nu$ with $g_\nu\in T_{n-1}(L)$; $f$ is
\emph{$X_n$-distinguished of degree $s$} if $g_s$ is a unit of $T_{n-1}(L)$,
$\|g_s\|=\|f\|$ and $\|g_\nu\|<\|g_s\|$ for $\nu>s$
\cite[5.2.1, Definition~1]{BGR84}.  For such $f$, Weierstrass division
\cite[5.2.1, Theorem~2]{BGR84} writes every element of $T_n(L)$ uniquely as
$qf+r$ with $r\in T_{n-1}(L)[X_n]$ of degree $<s$; hence
\begin{equation}\label{eq:wdiv}
  T_n(L)/(f)\ \text{is a free $T_{n-1}(L)$-module with basis }1,X_n,\dots,X_n^{s-1}.
\end{equation}
Call an $L$-algebra endomorphism of $T_n(L)$ \emph{elementary} if it is a
composite of substitutions $X_i\mapsto X_i\pm X_j^N$ ($i<j$, $N\ge1$, the other
variables fixed).  Each is an automorphism (the inverse substitution is again
elementary), and it preserves the Gauss norm: it does not increase $\|\cdot\|$, by multiplicativity and the
ultrametric inequality, since the variables go to elements of norm $\le1$, and
neither does its inverse.  Being given by the same integral formulas, it
extends to an elementary automorphism of $T_n(L')$ for every complete
$L'\supseteq L$ in $\Cw$.  For $f\ne0$ in $T_n(L)$ there is an elementary
automorphism $\sigma$ of the form $X_i\mapsto X_i+X_n^{N_i}$ ($i<n$) with
$\sigma(f)$ $X_n$-distinguished \cite[5.2.4, Propositions~1--2]{BGR84}.
An element of $T_n(L)$ that is $X_n$-distinguished of degree $s$ is still
$X_n$-distinguished of degree $s$ in $T_n(L')$, because the coefficients $g_\nu$
and their Gauss norms are unchanged and a unit of $T_{n-1}(L)$ is a unit of
$T_{n-1}(L')$.  For an ideal $\mathfrak a$ of $T_e(L)$ we write
$(T_e(L)/\mathfrak a)_{L'}=T_e(L')/\mathfrak aT_e(L')$.

\emph{The setting.}  Write the polydisc as
$\{s\in\Cw^e:|s_j-c_j|\le|\lambda_j|\}$ with $c_j\in L_0$ and
$\lambda_j\in L_0^\times$.  If its radii are only known to lie in
$|\overline{k_w}^\times|$, first replace $L_0$ by a finite extension containing
suitable $\lambda_j$; this is harmless, because a completion-independent tower
is one over every finite extension of $k_w$ (the remark after
Definition~\ref{def:tower}) and the conclusion does not mention $L_0$.  Put
$X_j=(s_j-c_j)/\lambda_j$, so that the analytic functions over $L_0$ on the
polydisc are the elements of $T_e(L_0)$, and let $f_1,\dots,f_k\in T_e(L_0)$
cut out $\mathcal X$.  Then $A=T_e(L_0)/(f_1,\dots,f_k)$, and
$A_{\Cw}=T_e(\Cw)/(f_1,\dots,f_k)$ is the affinoid algebra of $\mathcal X$ over
$\Cw$.  The point $x$ has normalized coordinates $\xi_j=(x_j-c_j)/\lambda_j$,
$|\xi_j|\le1$, and evaluation at $\xi$ is a ring homomorphism
$T_e(L')\to\Cw$ for every complete $L'\subseteq\Cw$.  It kills the $f_l$,
since $x\in\mathcal X$; let $\mathfrak m_x$ be its kernel on $A_{\Cw}$, a
maximal ideal.  Here, as for $\dim_\xi\cI$ in Theorem~\ref{thm:incidence},
$\dim_x\mathcal X$ is the Krull dimension of the local ring of the
$\Cw$-analytic space $\mathcal X$ at $x$ \cite[p.~300]{BGR84}, which equals
$\dim (A_{\Cw})_{\mathfrak m_x}=\height\mathfrak m_x$
\cite[7.3.2, Proposition~8(ii)]{BGR84}; it is the largest dimension of a local
irreducible component of $\mathcal X$ through $x$.  Let $j_1,\dots,j_b$ be the
indices with $x_{j_i}=u_i$, where $u_1,\dots,u_b$ is the tower, and put
$U_i=s_{j_i}=c_{j_i}+\lambda_{j_i}X_{j_i}\in T_e(L_0)$, so $U_i(\xi)=u_i$.  Let
$L'_0=L_0$ and let $L'_i$ be the closure of $L_0(u_1,\dots,u_i)$ in $\Cw$.  By
the remark after Definition~\ref{def:tower}, $L'_{i-1}$ is a finite extension of
$L_{i-1}$, so $u_i$ is transcendental over $L'_{i-1}$.

\emph{Claim 1 (normalization before base change).}  Let $L$ be as in the
conventions and $\mathfrak a\subsetneq T_e(L)$ an ideal, $D=T_e(L)/\mathfrak a$.
There are $m\le e$, an elementary automorphism $\sigma$ of $T_e(L)$, and for each
$m<j\le e$ an element $\omega_j\in\sigma(\mathfrak a)\cap T_j(L)$ that is
$X_j$-distinguished of some degree $s_j$, such that
$\sigma(\mathfrak a)\cap T_m(L)=0$.  For such data and every complete $L'$ with
$L\subseteq L'\subseteq\Cw$, let $\nu_{L'}\colon T_m(L')\to D_{L'}$ send $h$ to
the class of $\sigma^{-1}(h)$.  Then:
\begin{enumerate}[label=(\alph*)]
\item $\nu_{L'}$ is finite, $\nu_{L'}$ restricts to $\nu_L$ on $T_m(L)$
followed by $D\to D_{L'}$, and $D\otimes_{T_m(L)}T_m(L')\to D_{L'}$,
$\delta\otimes h\mapsto\delta\,\nu_{L'}(h)$, is an isomorphism;
\item $\nu_L$ is injective, and $\dim D=m$.
\end{enumerate}

\emph{Proof of Claim 1.}  Existence, by induction on $e$.  If $\mathfrak a=0$
take $m=e$ and $\sigma=\mathrm{id}$; this covers $e=0$.  Otherwise choose
$0\ne f\in\mathfrak a$ and an elementary $\sigma_e$ with $\sigma_e(f)$
$X_e$-distinguished.  The ideal $\mathfrak a'=\sigma_e(\mathfrak a)\cap
T_{e-1}(L)$ is proper, and by induction there are $m$, an elementary $\sigma'$
of $T_{e-1}(L)$ and $\omega_j\in\sigma'(\mathfrak a')\cap T_j(L)$ ($m<j\le
e-1$) as required for $\mathfrak a'$.  Extend $\sigma'$ to $T_e(L)$ by
$X_e\mapsto X_e$ and put $\sigma=\sigma'\sigma_e$ and
$\omega_e=\sigma'(\sigma_e(f))$.  The extended $\sigma'$ maps $T_{e-1}(L)$
onto itself (it restricts to the original $\sigma'$ there), so
$\sigma(\mathfrak a)\cap T_{e-1}(L)=\sigma'\bigl(\sigma_e(\mathfrak a)\cap
T_{e-1}(L)\bigr)=\sigma'(\mathfrak a')$, which gives
$\omega_j\in\sigma(\mathfrak a)\cap T_j(L)$ for $j<e$ and
$\sigma(\mathfrak a)\cap T_m(L)=\sigma'(\mathfrak a')\cap T_m(L)=0$.  Finally
$\sigma'$ acts on $\sum_\nu g_\nu X_e^\nu$ coefficientwise, preserving Gauss
norms and units, so $\omega_e$ is $X_e$-distinguished.

(a) Through the extension $\sigma_{L'}$ of $\sigma$, $D_{L'}\cong
T_e(L')/\sigma(\mathfrak a)T_e(L')$, and $\nu_{L'}$ becomes the map induced by
$T_m(L')\subseteq T_e(L')$.  Let
$F_{L'}=T_e(L')/(\omega_{m+1},\dots,\omega_e)$.  For $m<j\le e$, since
$\omega_{m+1},\dots,\omega_{j-1}\in T_{j-1}(L')$,
\[
  T_j(L')/(\omega_{m+1},\dots,\omega_j)\cong
  \bigl(T_j(L')/(\omega_j)\bigr)\otimes_{T_{j-1}(L')}
  T_{j-1}(L')/(\omega_{m+1},\dots,\omega_{j-1}),
\]
which by~\eqref{eq:wdiv} over $L'$ is free over
$T_{j-1}(L')/(\omega_{m+1},\dots,\omega_{j-1})$ on $1,X_j,\dots,X_j^{s_j-1}$.
By induction on $j$, $F_{L'}$ is a free $T_m(L')$-module on the monomials
$X_{m+1}^{\mu_{m+1}}\cdots X_e^{\mu_e}$ with $0\le\mu_j<s_j$; the same holds
over $L$ with the same monomials, so $F_L\otimes_{T_m(L)}T_m(L')\to F_{L'}$ is an
isomorphism.  Let $\bar{\mathfrak a}$ be the image of $\sigma(\mathfrak a)$ in
$F_L$.  Because $F_{L'}$ is generated over $T_m(L')$ by monomials lying in $F_L$,
the ideal $\bar{\mathfrak a}F_{L'}$ is the $T_m(L')$-submodule generated by
$\bar{\mathfrak a}$.  Right exactness of $\otimes$ gives
\[
  D\otimes_{T_m(L)}T_m(L')\cong(F_L/\bar{\mathfrak a})\otimes_{T_m(L)}T_m(L')
  \cong F_{L'}/\bar{\mathfrak a}F_{L'}\cong D_{L'},
\]
and $D_{L'}$, a quotient of $F_{L'}$, is a finite $T_m(L')$-module.  The
compatibility with $\nu_L$ is clear from the definition.

(b) $\nu_L(h)=0$ means $\sigma^{-1}(h)\in\mathfrak a$, that is
$h\in\sigma(\mathfrak a)\cap T_m(L)=0$.  So $D$ is integral over the subring
$\nu_L(T_m(L))\cong T_m(L)$, and $\dim D=\dim T_m(L)=m$
\cite[Corollary~5.9 and Theorems~5.10--5.11]{AM69}.
This proves Claim~1.

\emph{Claim 2 (flatness).}  For complete fields
$k_w\subseteq L\subseteq L'\subseteq\Cw$ and every $n\ge0$, $T_n(L')$ is a flat
$T_n(L)$-module.

\emph{Proof of Claim 2.}  Write $T_n=T_n(L)$ and $T'_n=T_n(L')$.  We show by
induction on $n$ that $\operatorname{Tor}_1^{T_n}(N,T'_n)=0$ for every finitely
generated $T_n$-module $N$.  Flatness follows: if $M'\to M$ is an injection of
finitely generated modules, $\operatorname{Tor}_1^{T_n}(M/M',T'_n)=0$ makes
$M'\otimes T'_n\to M\otimes T'_n$ injective, which suffices
\cite[Proposition~2.19]{AM69}.
For $n=0$, $L'$ is a vector space over the field $L$.  Let $n\ge1$.  A finitely
generated $N$ has a finite filtration with cyclic quotients $T_n/\mathfrak a$,
and the long exact $\operatorname{Tor}$ sequence reduces us to
$N=T_n/\mathfrak a$.  If $\mathfrak a=0$ there is nothing to prove.  Otherwise
choose $0\ne f\in\mathfrak a$ and an elementary $\sigma$ with $\sigma(f)$
$X_n$-distinguished.  Since $\sigma$ extends to an automorphism of $T'_n$
restricting to $\sigma$ on $T_n$, transport of structure along this pair
identifies $\operatorname{Tor}_1^{T_n}(T_n/\mathfrak a,T'_n)$ with
$\operatorname{Tor}_1^{T_n}(T_n/\sigma(\mathfrak a),T'_n)$ (twisting the module
structures by $\sigma^{-1}$ is an exact autoequivalence of $T_n$-modules that
commutes with $\otimes$; it carries $T_n/\mathfrak a$ to a module isomorphic to
$T_n/\sigma(\mathfrak a)$, and carries $T'_n$ to a module isomorphic to $T'_n$
through $\sigma$ on $T'_n$, which restricts to $\sigma$ on $T_n$).  So we may
assume that $\mathfrak a$ contains an element $\omega$ that is
$X_n$-distinguished of some degree $s$.

Put $S=T_n/(\omega)$ and $S'=T'_n/(\omega)=S\otimes_{T_n}T'_n$.  Since $T'_n$
is a domain, $\omega$ is a nonzerodivisor on it, so
$\operatorname{Tor}_1^{T_n}(S,T'_n)=0$ (resolve $S$ by
$0\to T_n\xrightarrow{\omega}T_n$).  Let $N=T_n/\mathfrak a$, an $S$-module,
and choose an exact sequence $0\to K\to F\to N\to0$ of $S$-modules with $F$ free
over $S$.  Then $\operatorname{Tor}_1^{T_n}(F,T'_n)=0$, and
$M\otimes_{T_n}T'_n=M\otimes_SS'$ for every $S$-module $M$; so the long exact
sequences over $T_n$ and over $S$ give
\[
  \operatorname{Tor}_1^{T_n}(N,T'_n)=\ker\bigl(K\otimes_SS'\to F\otimes_SS'\bigr)
  =\operatorname{Tor}_1^{S}(N,S').
\]
By~\eqref{eq:wdiv} over $L$ and over $L'$, $S$ is free over $T_{n-1}$ and
$S'$ is free over $T'_{n-1}$, both on $1,X_n,\dots,X_n^{s-1}$, so
$S\otimes_{T_{n-1}}T'_{n-1}\to S'$ is an isomorphism.  A free $S$-resolution
$P_\bullet\to N$ is a free $T_{n-1}$-resolution, and
$P_\bullet\otimes_SS'=P_\bullet\otimes_{T_{n-1}}T'_{n-1}$; hence
$\operatorname{Tor}_1^S(N,S')=\operatorname{Tor}_1^{T_{n-1}}(N,T'_{n-1})$.
This vanishes by induction, because $N$ is finite over $S$, hence over
$T_{n-1}$.  This proves Claim~2.

\emph{Claim 3 (the dimension at the point).}  Let $L$ be as in the conventions,
$\mathfrak P\subset T_e(L)$ a prime ideal, $B=T_e(L)/\mathfrak P$, and suppose
$h(\xi)=0$ for every $h\in\mathfrak P$.  Let $\bar{\mathfrak m}$ be the kernel
of evaluation at $\xi$ on $B_{\Cw}=T_e(\Cw)/\mathfrak PT_e(\Cw)$.  Then
$\height\bar{\mathfrak m}\ge\dim B$.

\emph{Proof of Claim 3.}  Apply Claim~1 to $\mathfrak a=\mathfrak P$, and
put $m=\dim B$, $T=T_m(L)$, $T_{\Cw}=T_m(\Cw)$ and $\nu=\nu_L$; the map
$\nu_{\Cw}$ is that of Claim~1 with $L'=\Cw$.  Then $B$ is a domain containing $\nu(T)\cong T$ and finite over
it, hence a finitely generated torsion-free $T$-module.  Choose $b_1,\dots,b_\rho$
in $B$ forming a basis of $B\otimes_T\Frac T$.  Clearing the denominators of the
coordinates of finitely many generators gives $0\ne c\in T$ such that
$\beta\mapsto$ (the coordinates of $c\beta$) is an injective $T$-linear map
$B\hookrightarrow T^\rho$.  By Claim~2, $T_{\Cw}$ is flat over $T$, so by
Claim~1(a)
\[
  B_{\Cw}\cong B\otimes_TT_{\Cw}\hookrightarrow T_{\Cw}^\rho ,
\]
and $B_{\Cw}$ is a torsion-free $T_{\Cw}$-module through $\nu_{\Cw}$: no nonzero
element of $\nu_{\Cw}(T_{\Cw})$ is a zero divisor of $B_{\Cw}$.

Every element $a$ of a minimal prime $\mathfrak Q$ of the noetherian ring
$B_{\Cw}$ is a zero divisor.  Indeed, $\mathfrak Q(B_{\Cw})_{\mathfrak Q}$ is
nilpotent, so $za^l=0$ for some $z\notin\mathfrak Q$ and $l\ge1$; with $l$
minimal, $a\cdot za^{l-1}=0$ and $za^{l-1}\ne0$.  Hence
$\nu_{\Cw}^{-1}(\mathfrak Q)=0$ for every minimal prime $\mathfrak Q$.  Choose a
minimal prime $\mathfrak Q\subseteq\bar{\mathfrak m}$, and put
$\Delta=B_{\Cw}/\mathfrak Q$.  This is a domain containing $T_{\Cw}$ through
$\nu_{\Cw}$, and finite over it by Claim~1(a).

Since $T_{\Cw}$ is factorial, hence normal, going down holds for
$T_{\Cw}\subseteq\Delta$ \cite[Theorem~5.16]{AM69}.
The contraction $\mathfrak n$ of $\bar{\mathfrak m}/\mathfrak Q$ to $T_{\Cw}$ is
the kernel of $h\mapsto(\sigma^{-1}h)(\xi)$, that is, of evaluation at the point
$\bar\xi=((\sigma^{-1}X_1)(\xi),\dots,(\sigma^{-1}X_m)(\xi))$, where
$|\bar\xi_l|\le1$ because $\|\sigma^{-1}X_l\|=1$.  Grouping the monomials of
$h\in T_{\Cw}$ according to the first variable that occurs gives
$h-h(0)\in(X_1,\dots,X_m)$, so $(X_1,\dots,X_m)$ is the kernel of evaluation at
$0$; in the same way $T_{\Cw}/(X_1,\dots,X_l)\cong T_{m-l}(\Cw)$, a domain, so
\[
  0\subsetneq(X_1)\subsetneq(X_1,X_2)\subsetneq\cdots\subsetneq(X_1,\dots,X_m)
\]
is a chain of primes.  The automorphism $h\mapsto h(X-\bar\xi)$ of $T_{\Cw}$
(a substitution by elements of norm $\le1$, with inverse $h\mapsto h(X+\bar\xi)$)
carries the kernel of evaluation at $0$ onto the kernel $\mathfrak n$ of
evaluation at $\bar\xi$, and the chain onto a chain of primes ending at
$\mathfrak n$.  So $\height\mathfrak n\ge m$.  Going down lifts this chain to a chain of length $m$
in $\Delta$ ending at $\bar{\mathfrak m}/\mathfrak Q$, and pulling back to
$B_{\Cw}$ gives $\height\bar{\mathfrak m}\ge m$.  This proves Claim~3.

\emph{Claim 4 (the tower).}  Let $\mathfrak p$ be a minimal prime of $A$
contained in the kernel of the point $x\colon A\to\Cw$, and let
$\tilde{\mathfrak p}\subset T_e(L_0)$ be its preimage, a prime ideal with
$h(\xi)=0$ for all $h\in\tilde{\mathfrak p}$.  For $0\le i\le b$ put
\[
  J_i=\tilde{\mathfrak p}\,T_e(L'_i)+(U_1-u_1,\dots,U_i-u_i),\qquad
  A_i=T_e(L'_i)/J_i ,
\]
so $A_0=A/\mathfrak p$.  Then $A_i\ne0$ and $\dim A_i\le\dim A/\mathfrak p-i$.

\emph{Proof of Claim 4.}  Evaluation at $\xi$ is a ring homomorphism
$T_e(L'_i)\to\Cw$ that kills $\tilde{\mathfrak p}$ and every $U_l-u_l$, so it
kills $J_i$ and $A_i\ne0$.  For the bound we use induction on $i$, the case
$i=0$ being trivial.  Let $1\le i\le b$.  The ring $A_{i-1}$ is a nonzero
noetherian $L'_{i-1}$-affinoid algebra.  Let
$\mathfrak q_1,\dots,\mathfrak q_k\subset T_e(L'_{i-1})$ be the minimal primes
over $J_{i-1}$, and put
\[
  D_j=T_e(L'_{i-1})/\mathfrak q_j,\qquad m_j=\dim D_j\le\dim A_{i-1},\qquad
  D_{j,L'_i}=T_e(L'_i)/\mathfrak q_jT_e(L'_i).
\]
We normalize \emph{before} adjoining $u_i$.  Claim~1 over $L=L'_{i-1}$, with
$\mathfrak a=\mathfrak q_j$, gives a finite injective
$\nu\colon T_{m_j}(L'_{i-1})\to D_j$ whose extension
$\nu_{L'_i}\colon T_{m_j}(L'_i)\to D_{j,L'_i}$ is finite and compatible with
$\nu$.  The image of $U_i$ in $D_j$ is integral over $\nu(T_{m_j}(L'_{i-1}))$:
there is a monic
\[
  P(Y)=Y^N+c_1Y^{N-1}+\cdots+c_N,\qquad c_l\in T_{m_j}(L'_{i-1}),
\]
with $\sum_l\nu(c_l)U_i^{N-l}=0$ in $D_j$, where $c_0=1$.  Map this relation to
$D_{j,L'_i}$ and reduce modulo $U_i-u_i$.  The element
\[
  P(u_i)=u_i^N+c_1u_i^{N-1}+\cdots+c_N\in T_{m_j}(L'_i)
\]
then satisfies $\nu_{L'_i}(P(u_i))=0$ in $D_{j,L'_i}/(U_i-u_i)$.  The constant
term of $P(u_i)$, its coefficient of $X^0$, is
$u_i^N+c_1(0)u_i^{N-1}+\cdots+c_N(0)$, where $c_l(0)\in L'_{i-1}$ is the
constant term of $c_l$.  This is a monic polynomial over $L'_{i-1}$ evaluated at
$u_i$, hence nonzero, since $u_i$ is transcendental over $L'_{i-1}$.  So
$P(u_i)\ne0$.

The ring $D_{j,L'_i}/(U_i-u_i)$ is a finite module over $T_{m_j}(L'_i)$
annihilated by $P(u_i)$.  It is therefore zero or integral over a quotient of
$T_{m_j}(L'_i)/(P(u_i))$, and by incomparability \cite[Corollary~5.9]{AM69} its
dimension is at most $\dim T_{m_j}(L'_i)/(P(u_i))$.  The latter is at most
$m_j-1$: every chain of primes containing $P(u_i)\ne0$ in the domain
$T_{m_j}(L'_i)$ of dimension $m_j$ extends downward by the prime $0$.  (If
$m_j=0$, then $P(u_i)$ is a nonzero constant and the ring is zero.)

Now $(\mathfrak q_1\cdots\mathfrak q_k)^M\subseteq J_{i-1}$ for some $M$,
because the nilradical of the noetherian ring $A_{i-1}$ is nilpotent.  So every
prime $\mathfrak Q$ of $T_e(L'_i)$ containing $J_i\supseteq J_{i-1}T_e(L'_i)$
contains the product of the ideals $\mathfrak q_jT_e(L'_i)$, hence one of them.
A chain of primes of $A_i$ is therefore a chain of primes containing
$\mathfrak q_jT_e(L'_i)+(U_i-u_i)$ for some $j$, that is, a chain in
$D_{j,L'_i}/(U_i-u_i)$, and its length is at most $m_j-1\le\dim A_{i-1}-1$.
Hence $\dim A_i\le\dim A_{i-1}-1\le\dim A/\mathfrak p-i$.  This proves Claim~4.

\emph{Conclusion.}  By Claim~4 with $i=b$, $0\le\dim A_b\le\dim A/\mathfrak p-b$,
so $\dim A/\mathfrak p\ge b$.  By Claim~3 for $L=L_0$ and
$\mathfrak P=\tilde{\mathfrak p}$, the kernel $\bar{\mathfrak m}$ of evaluation
at $\xi$ on $T_e(\Cw)/\tilde{\mathfrak p}T_e(\Cw)=A_{\Cw}/\mathfrak pA_{\Cw}$
has height at least $\dim A/\mathfrak p$.  A chain of primes descending from
$\bar{\mathfrak m}$ lifts to one descending from $\mathfrak m_x$, so
\[
  \dim_x\mathcal X=\height\mathfrak m_x\ge\height\bar{\mathfrak m}
  \ge\dim A/\mathfrak p\ge b.\qedhere
\]
\end{proof}

\begin{theorem}\label{thm:tower-defect}
If $K$ contains a completion-independent tower of length $b$, then
$\delta_g\le d-b$ for every packet $g$ over $K$.
\end{theorem}

\begin{proof}
Choose a model $(S,x)$ as in the proof of
Theorem~\ref{thm:presentation-length}, with its polynomials $\tilde p_\nu$,
and with the $u_i$ among the coordinates of $x$ (in the proof of
Lemma~\ref{lem:model} the new point is $(x,\Sigma)$, so putting the $u_i$ into
$\Sigma$ makes them coordinates, and shrinking $S$ to an affine open subset
keeps them), and let $q_1,\dots,q_l\in\kbar[s_1,\dots,s_e]$
generate the ideal of $S\subseteq\mathbb A^e$.  By the proof of
Theorem~\ref{thm:presentation-length}, the incidence $\cI$ is isomorphic near
$x$ to $\{s\in S:\tilde p_\nu(s,y(s))=0\ \forall\nu\}$.  The point $x$ is
generic over $\kbar$ on $S$, so Lemma~\ref{lem:continuation}(b) applies to
$g$, with a seed in $\kbar(t)^{r_{V_g}}$ (Section~\ref{sec:evaluation}).  The
coefficients of the $\tilde p_\nu$ are quotients of polynomials over $\kbar$
whose denominators do not vanish at the generic point $x$.  Take an affinoid
polydisc $N_0=\{s\in\Cw^e:\|s-z\|\le|\lambda|\}$ containing $x$, with
$z\in\kbar^e$ and $\lambda\in\kbar^\times$, so small that
Lemma~\ref{lem:continuation}(b) applies to it and that these denominators
vanish nowhere on $N_0$.  Let $L_0$ be a finite extension of $k_w$ containing
$z$, $\lambda$, the constants $c$ of Section~\ref{subsec:families} for $S$ and
the matrix of $g$, the coefficients of the seed, and the coefficients of the
$\tilde p_\nu$.  By Lemma~\ref{lem:continuation}(b) with $L=L_0$, and because a
rational function over $L_0$ whose denominator vanishes nowhere on
$S(\Cw)\cap N_0$ is an element of the $L_0$-affinoid algebra of $S\cap N_0$ (proof
of Lemma~\ref{lem:continuation}(b)), each $s\mapsto\tilde p_\nu(s,y(s))$ on
$S(\Cw)\cap N_0$ is given by an element of the reduction of that algebra, a
quotient of $T_e(L_0)$; let $F_\nu\in T_e(L_0)$ lift it.  Then
\[
  \mathcal X=\{s\in N_0:\ q_j(s)=0\ (j\le l),\ F_\nu(s)=0\ \forall\nu\}
  =\{s\in S(\Cw)\cap N_0:\ \tilde p_\nu(s,y(s))=0\ \forall\nu\}
\]
is the zero set of finitely many analytic functions over $L_0$ on an affinoid
polydisc over $L_0$, and $\dim_x\mathcal X=p_g$.  Lemma~\ref{lem:dimension-drop}
gives $p_g\ge b$, and Proposition~\ref{prop:defect} gives
$\delta_g=d-p_g\le d-b$.
\end{proof}

\begin{corollary}\label{cor:tower}
\begin{enumerate}[label=(\alph*)]
\item If $K$ is the algebraic closure in $\Cw$ of $\kbar(u_1,\dots,u_d)$ for a
completion-independent tower, then $\per_w$ is injective on $\cP_K$.  In
particular this holds for the algebraic closure of $\kbar(u)$ whenever $u$ is
transcendental over $k_w$.
\item If $K$ is the algebraic closure of $\kbar(u_1,u_2,\dots)$ for an
infinite completion-independent tower, then $\per_w$ is injective on
$\cP_K$.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) By Theorem~\ref{thm:tower-defect}, $P_g=0$ for every packet.  (b) Let
$K_N$ be the algebraic closure of $\kbar(u_1,\dots,u_N)$.  For a packet $g$
defined over $K_N$ and $N'\ge N$, Proposition~\ref{prop:structure}(2) and~(6)
show that, for every degree $d'$, the saturated lattice of functional linear
relations of $z_{d'}(g)$
over $K_{N'}$ has a basis over $K_N[t]$, so the relations of $R_K(g)$ are
spanned by those of $R_{K_{N'}}(g)$ and $R_{K_{N'}}(g)\to R_K(g)$ is
injective.  An element of $R_K(g)$ with value zero has its finitely many
coefficients in some $K_{N'}$, so it lies in the image of $R_{K_{N'}}(g)$, and
vanishes there by (a).
\end{proof}

\begin{lemma}\label{lem:explicit-towers}
Write $k_w=\mathbb F_Q((\varpi))$ with a uniformizer $\varpi$.  Let
$\ell_1,\ell_2,\dots$ be distinct primes, choose
$c_{i,n}\in\mathbb F_{Q^{\ell_i^n}}$ of degree exactly $\ell_i^n$ over
$\mathbb F_Q$, and put $u_i=\sum_{n\ge1}c_{i,n}\varpi^n$.  Then $u_1,u_2,\dots$ is
an infinite completion-independent tower.
\end{lemma}

\begin{proof}
Let $E_{i-1}$ be the union of the finite fields $\mathbb F_{Q^m}$ with every
prime factor of $m$ among $\ell_1,\dots,\ell_{i-1}$.  The field
$E_{i-1}((\varpi))$ of Laurent series is complete, hence closed in $\Cw$, and
contains $k_w$ and $u_1,\dots,u_{i-1}$; so $L_{i-1}\subseteq
E_{i-1}((\varpi))$.  Each $\sigma\in\operatorname{Gal}(\Fbar/E_{i-1})$ acts on
$\Fbar((\varpi))$ coefficientwise by a field automorphism fixing
$E_{i-1}((\varpi))$.  Since $E_{i-1}\cap\mathbb F_{Q^{\ell_i^n}}=\mathbb F_Q$,
the orbit of $c_{i,n}$ under this group has $\ell_i^n$ elements, so the orbit
of $u_i$ is infinite.  An element algebraic over $E_{i-1}((\varpi))$ has
finitely many images under automorphisms fixing that field, so $u_i$ is
transcendental over it, hence over $L_{i-1}$.
\end{proof}

So Corollary~\ref{cor:tower}(b) applies to coefficient fields of infinite
transcendence degree.

\begin{theorem}\label{thm:period-base}
Let $Y_1,\dots,Y_h\in\cP_{\kbar}(\sC(\kbar),w)$ be formal periods whose values
$y_i=\per_w(Y_i)$ are algebraically independent over $\kbar$, let
$u_1,\dots,u_b$ be a completion-independent tower, and let $K$ be the
algebraic closure of $\kbar(y_1,\dots,y_h,u_1,\dots,u_b)$ in $\Cw$.  Then $K$
has transcendence degree $h+b$ over $\kbar$, and
\[
  \ker(\per_w|_{\cP_K})=\cP_K\cap\sqrt{(Y_1-y_1,\dots,Y_h-y_h)\,
  \cP_K[\mathcal M^{-1}]},\qquad \mathcal M=\{s:\per_w(s)\ne0\}.
\]
The same formula holds if $u_1,u_2,\dots$ is an infinite
completion-independent tower and $K$ is the algebraic closure of
$\kbar(y_1,\dots,y_h,u_1,u_2,\dots)$.
\end{theorem}

\begin{proof}
The $Y_i$ lie in $R(g)$ for a packet $g$ over $\kbar$, and $\cP_{\kbar}\to\cP_K$
is injective by the argument of Corollary~\ref{cor:tower}(b).  Choosing seeds
in $\kbar(t)$, Lemma~\ref{lem:field-of-values} puts every $y_i$ in a finite
extension $L_0$ of $k_w$, so the $u_j$ form a completion-independent tower over
every finite extension of $L_0$; hence they are algebraically independent
over $\kbar(y)$, and $d=h+b$.  Theorem~\ref{thm:tower-defect} gives
$\delta_{g'}\le h$ for every packet $g'$, so the maximum of the $\delta$'s is at
most $h$.  Take the model $S=\mathbb A^{h+b}$ with $x=(y,u)$, the packet $g$
(whose matrix does not depend on $s$, so $y(s)$ is constant), the polynomials
$f_i=F_i(Y)-s_i$ where $Y_i$ is the image of $F_i\in\kbar[Z]$, and
$b_l=s_{h+l}$.  The only solution of~\eqref{eq:presentation} is $x$, so this is
a presentation of length $h$; it has maximal length by
Theorem~\ref{thm:presentation-length}, and Theorem~\ref{thm:presentation}
applies with $\hat f_i=Y_i-y_i$.

For an infinite tower let $K_N$ be the algebraic closure of
$\kbar(y_1,\dots,y_h,u_1,\dots,u_N)$.  Generators and rules (P1)--(P3) over
$K_N$ are generators and rules over $K$, so sending each symbol to itself
defines a $K_N$-algebra homomorphism $j_N\colon\cP_{K_N}\to\cP_K$ with
$\per_w\circ j_N=\per_w$ and $j_N(Y_i)=Y_i$.  Let $R\in\cP_K$ have
$\per_w(R)=0$.  By Theorem~\ref{thm:colimit}, $R=\iota_{g'}(F)$ for a packet
$g'$ over $K$ and some $F\in K[Z]$; for $N$ large the matrices of $g'$ and the
coefficients of $F$ lie in $K_N$, and then $R=j_N(R_N)$ with
$R_N=\iota_{g'}(F)\in\cP_{K_N}$ and $\per_w(R_N)=0$.  The finite case and
Theorem~\ref{thm:presentation} give $m\ge1$, $s\in\cP_{K_N}$ with
$\per_w(s)\ne0$ and $A_i\in\cP_{K_N}$ with $sR_N^m=\sum_iA_i(Y_i-y_i)$;
applying $j_N$ gives the same relation in $\cP_K$, with
$\per_w(j_N(s))=\per_w(s)\neq0$, so $R$ lies in the right-hand side.  The
reverse inclusion holds because $\per_w$ extends to $\cP_K[\mathcal M^{-1}]$,
$\per_w(Y_i-y_i)=0$ and $\per_w$ is nonzero on $\mathcal M$.
\end{proof}

\begin{example}\label{ex:carlitz-repaired}
For $K$ the algebraic closure of $\kbar(\Omega(\theta))$ at $w=\infty$,
Theorem~\ref{thm:period-base} with $h=1$, $b=0$ and $Y_1=Z$ (the formal
Carlitz period, Proposition~\ref{thm:carlitz}) shows that the single
assignment $Z=\Omega(\theta)$ accounts for every relation among the periods of
all regular Frobenius modules over $K$, up to radical and localization.
\end{example}

\section{Algorithms}
\label{sec:algorithms}

\emph{Input conventions.}  Elements of $\kbar$ are given by their minimal
polynomials over $k$ together with data singling out a root; we assume exact
arithmetic in finite extensions of $k$, factorization of polynomials over
them, computation of valuations at places of $k$ and their extensions,
and, at the place $w$, approximation of algebraic numbers in $\Cw$ to any
prescribed precision for a fixed embedding $\kbar\subset\Cw$.  A Betti vector is
given by a regular module $B$ over $\kbar$ and a vector $r\in\kbar(t)^n$ with
$\|B\tau r-r\|<M_B^{-1/(q-1)}$.  With $\rho=M_B^{-1/(q-1)}$ and
$\epsilon=\|B\tau r-r\|$, the differences
$(B\tau)^{N+1}r-(B\tau)^Nr=(B\tau)^N(B\tau r-r)$ have Gauss norm at most
$\rho(\epsilon/\rho)^{q^N}$, by the estimate in the proof of
Proposition~\ref{prop:evaluation}(a); so the iterates $(B\tau)^Nr$ are Cauchy in
$\cG$, and their limit $\gamma$ is a Betti vector with
$\|\gamma-r\|\le\epsilon$ and $\|\gamma-(B\tau)^Nr\|\le\rho(\epsilon/\rho)^{q^N}$.
It is the only Betti vector at Gauss distance less than $\rho$ from $r$, by
Lemma~\ref{lem:threshold}.  No oracle for the vanishing
of a numerical period expression is used.

\begin{lemma}[zero test]\label{lem:zero-test}
Let $v=D\tau v$ be a Betti vector of a known $D$, and let $\tilde v$ be an
approximation with $\|v-\tilde v\|<\|D\|^{-1/(q-1)}$.  Then $v=0$ if and only
if $\|\tilde v\|<\|D\|^{-1/(q-1)}$.
\end{lemma}

\begin{proof}
If $v\ne0$ then $\|v\|\ge\|D\|^{-1/(q-1)}>\|v-\tilde v\|$ by
Lemma~\ref{lem:threshold}, so $\|\tilde v\|=\|v\|$.
\end{proof}

\subsection{Rational solutions}

\begin{theorem}\label{thm:rational-sections}
There is an algorithm which, given $C\in\GL_n(\kbar(t))$, computes an
$F$-basis of $\mathrm{Sol}(C)=\{x\in\kbar(t)^n:x=C\,\tau x\}$.
\end{theorem}

The difficulty is that $\mathrm{Sol}(C)$ contains polynomials of unbounded
degree, already for $x=\tau x$; the algorithm bounds the coefficients of a
solution of least degree only.

\begin{proof}
\emph{Step A: non-constant poles.}  For $\beta\in\kbar\setminus\Fbar$ and
$j\in\mathbb Z$ put $\beta_j=\beta^{q^j}$, and for $0\ne x\in\mathrm{Sol}(C)$
let $m_j$ be the least order at $\beta_j$ of the nonzero coordinates of $x$.
Since $\tau$ maps $t-\beta_{j-1}$ to $t-\beta_j$, the equations $x=C\tau x$ and
$\tau x=C^{-1}x$ give
\[
  m_j\ge m_{j-1}+\ord_{\beta_j}C,\qquad m_{j-1}\ge m_j+\ord_{\beta_j}C^{-1},
\]
where $\ord$ of a matrix is the least order of its entries; so $m_j=m_{j-1}$
unless $\beta_j$ is a zero or pole of an entry of $C$ or $C^{-1}$.  There are
finitely many such singular points; membership of two of them in one orbit
is decidable, since heights satisfy $h(\beta^{q^j})=q^jh(\beta)$ and $h(\beta)>0$
for $\beta\notin\Fbar$.  On each orbit with singular indices
$j_-\le\dots\le j_+$ we have $m_j=0$ for $j<j_-$ (a rational vector has finitely
many zeros and poles), and likewise $m_j=m_{j_+}=0$ for $j\ge j_+$, hence
$m_j\ge-e_j$ with
$e_j=-\sum_{j_-\le i\le j}\min(0,\ord_{\beta_i}C)$.  Let $\Delta\in\kbar[t]$ be
the product of $(t-\beta_j)^{e_j}$ over the singular orbits and
$j_-\le j\le j_+$.  For $x\in\mathrm{Sol}(C)$, $\Delta x$ has poles only at
points of $\Fbar$, and multiplying by a suitable $\mu\in\Fq[t]$, which
satisfies $\tau\mu=\mu$, makes it polynomial.  So $\mathrm{Sol}(C)\neq0$ if and
only if
\begin{equation}\label{eq:poly-system}
  w=C_1\,\tau w,\qquad C_1=\frac{\Delta}{\tau\Delta}\,C,
\end{equation}
has a nonzero polynomial solution, and then $x=w/\Delta\in\mathrm{Sol}(C)$.

\emph{Step B: a solution of least degree.}  Suppose a nonzero polynomial
solution exists, let $m$ be the least degree, and let $V_m$ be the
$\Fq$-space of polynomial solutions of degree at most $m$.  Elements of $V_m$
that are linearly independent over $\Fq$ are independent over $F$: from a
relation $\sum f_jw_j=0$ with $f_j\in\Fq[t]$, not all divisible by $t$, the
vector $\sum f_j(0)w_j$ is a nonzero element of $V_m$ divisible by $t$, and
dividing by $t$ (which commutes with $\tau$) gives a solution of smaller
degree.  So $\dim_{\Fq}V_m\le n$ by Lemma~\ref{lem:independence}.  Let $L$ be a
finite extension of $k$ containing the coefficients of $C_1$ and let $w\in
V_m\setminus0$.  Every $\sigma\in\operatorname{Aut}(\kbar/L)$ maps $w$ into
$V_m$, so the field $L(w)$ generated by the coefficients of $w$ has at most
$q^n$ embeddings over $L$.  Writing $C_1=N_1/d_1$ with $d_1\in L[t]$, the
coefficients of $w$ are $L$-linear combinations of those of $\tau w$, so
$L(w)=L\cdot L(w)^q$, and $L(w)/L$ is separable.  Hence
$[L(w):k]\le N:=q^n[L:k]$.

\emph{Step C: a finite candidate set.}  For each place $v$ of $k$ let
$c_v\ge0$ be such that $v'_{\mathrm G}(C_1^{-1})\ge-c_v$ for every extension
$v'$ of $v$ to $\kbar$, where $v'_{\mathrm G}$ is the Gauss valuation in $t$;
writing the entries over monic denominators, $c_v$ can be computed from the
Newton polygons of the numerator coefficients, and $c_v=0$ for almost all
$v$.  If $\nu$ is the least $v'$-valuation of a coefficient of $w$, then
$\tau w=C_1^{-1}w$ gives $q\nu\ge\nu-c_v$, so every conjugate of every
coefficient of $w$ has valuation at least $-c_v/(q-1)$ at every place.  The
minimal polynomial over $k$ of a coefficient has degree at most $N$ and
coefficients in the finite, computable set
$\{\beta\in k:\ord_v\beta\ge-Nc_v\ \text{for all }v\}$.  Let $\mathcal U$ be the
finite set of roots of all monic polynomials of degree at most $N$ with
coefficients in this set, and $e_1,\dots,e_R$ an $\Fq$-basis of its span.  A
solution of least degree has the form $w=\sum_je_jf_j$ with
$f_j\in\Fq[t]^n$, and~\eqref{eq:poly-system} becomes
$\sum_je_jd_1f_j=\sum_je_j^qN_1f_j$; expanding in an $\Fq$-basis of the span
of the products occurring gives a homogeneous linear system over $\Fq[t]$ for
the $f_j$, solvable by polynomial linear algebra.  A nonzero solution gives
$w\neq0$; if there is none, $\mathrm{Sol}(C)=0$.

\emph{Step D: induction on $n$.}  Given $0\ne x_0\in\mathrm{Sol}(C)$, take
$P\in\GL_n(\kbar(t))$ with first column $x_0$.  Then
$P^{-1}C\tau(P)=\left(\begin{smallmatrix}1&b\\0&C'\end{smallmatrix}\right)$,
and $x=P(x_1,z)$ lies in $\mathrm{Sol}(C)$ if and only if $z\in\mathrm{Sol}(C')$
and $x_1-\tau x_1=b\,\tau z$.  Compute an $F$-basis $z_1,\dots,z_e$ of
$\mathrm{Sol}(C')$ inductively and put $h_j=b\,\tau z_j$; for $z=\sum f_jz_j$
with $f_j\in F$ we need $x_1-\tau x_1=\sum f_jh_j$.  For a nonperiodic orbit
with representative $\beta$ and $h\in\kbar(t)$ let
$\partial_\beta(h)=\sum_{i\in\mathbb Z}\tau^{-i}\pp_{\beta_i}(h)$, a principal part
at $\beta$ (a finite sum), where $\pp_\gamma$ is the principal part at
$\gamma$.  Then $h=x_1-\tau x_1$ has a solution $x_1\in\kbar(t)$ if and only if
$\partial_\beta(h)=0$ for every nonperiodic orbit.  Necessity is telescoping,
since $\pp_\gamma(\tau x)=\tau\pp_{\gamma^{1/q}}(x)$.  For sufficiency, give $x_1$ the
principal parts $\sum_{j\le i}\tau^{i-j}\pp_{\beta_j}(h)$ at $\beta_i$, which vanish
for $i$ large because they equal $\tau^i\partial_\beta(h)$ there; at a periodic
orbit of length $e'$ the coefficient equations reduce to $c-c^{q^{e'}}=d$, and
for the polynomial part to $c-c^q=d$, all solvable in $\kbar$.  Elements of $F$
are regular at nonconstant points and $\partial_\beta(fh)$ is the principal
part of $f\,\partial_\beta(h)$, so the conditions
$\sum_jf_j\partial_\beta(h_j)=0$ are $F$-linear in $(f_j)$ with values in a
finite-dimensional $F$-space of principal parts of bounded order with
coefficients in a finite extension $L'$ of $\Fq(\beta)$.  (It is
finite-dimensional because multiplication by $f\in F$ acts on the successive
quotients of the filtration by pole order through $f(\beta)$, so that $F$ acts
on each of these quotients, a copy of $L'$, through the field
$\Fq(\beta)\cong F$, over which $L'$ is finite.)  Solving them and lifting
by the construction above, together with $x_0$, gives an $F$-basis of
$\mathrm{Sol}(C)$, because the solutions of $x_1=\tau x_1$ in $\kbar(t)$ are $F$.
\end{proof}

\subsection{The least rational support}

\begin{theorem}\label{thm:support}
There is an algorithm which, given a Betti vector $g$ of a regular module $B$
over $\kbar$ of rank $n$, computes its least rational support $U_g$.
\end{theorem}

\begin{proof}
Test $g=0$ by Lemma~\ref{lem:zero-test}.  For $m=1,\dots,n$ let
$d_m\in\kbar[t]\setminus0$ clear the denominators of $\bigwedge^mB$ and
$A_m=d_m\bigwedge^mB$.  If $W$ is an $m$-dimensional subspace with
$B\tau(W)=W$ and $w$ is a Plücker vector of $W$ with coprime polynomial
coordinates, then $A_m\tau w=c\,w$ with $c\in\kbar[t]$: $\bigwedge^mB\tau w$ is a
Plücker vector of $B\tau(W)=W$; $c$ is a polynomial because $w$ is primitive;
$c$ divides $\det A_m$ because $\operatorname{adj}(A_m)c\,w=\det(A_m)\tau w$ and
$\tau w$ is primitive; and replacing $w$ by $\lambda w$ replaces $c$ by
$\lambda^{q-1}c$, so $c$ may be taken monic.  For each $m$ and each monic
divisor $c$ of $\det A_m$, compute by Theorem~\ref{thm:rational-sections} an
$F$-basis $w_1,\dots,w_s$ of $\mathrm{Sol}(c^{-1}A_m)$, and decide whether its
span contains $w\ne0$ with $g\wedge w=0$.  The vectors $g\wedge w_j$ are Betti
vectors of the single system $c^{-1}d_m\bigwedge^{m+1}B$, so their ranks over
$F$ and over $\cG$ agree (Lemma~\ref{lem:independence}); the rank is the
largest $k$ for which some $k$-fold exterior product of them, a Betti vector of
a known system, is nonzero, which Lemma~\ref{lem:zero-test} decides.  The
approximations are obtained by replacing $r$ by $(B\tau)^Nr$, which is within
$\rho(\epsilon/\rho)^{q^N}$ of $g$, with $N$ chosen so that the resulting error
in each exterior product is below the threshold $\|D\|^{-1/(q-1)}$ of its
system $D$; both quantities are computable.  If the
rank is less than $s$, enumerating $f\in\Fq[t]^s$ and testing
$g\wedge\sum f_jw_j=0$ in the same way finds a nonzero $w=\sum f_jw_j$ with
$g\wedge w=0$.

For $w\ne0$ the space $W(w)=\{x\in E^n:x\wedge w=0\}$ has dimension at most
$m$ (a basis of $W(w)$ extended to a basis of $E^n$ divides every wedge
monomial occurring in $w$), and $g\wedge w=0$ means $g\in W(w)\otimes\cG$, so
$U_g\subseteq W(w)$ and $\dim U_g\le m$.  Conversely, at $m=\dim U_g$ the
normalized primitive Plücker vector of $U_g$, which is $B\tau$-stable by
Lemma~\ref{lem:support}, is found.  So the first $m$ at which the test
succeeds is $\dim U_g$, and then $U_g=W(w)$.
\end{proof}

\subsection{Relations of bounded degree}

\begin{theorem}\label{thm:bounded}
There is an algorithm which, given a packet $g$ of Betti vectors of regular
modules over $\kbar$ and an integer $d\ge0$, computes a $\kbar$-basis of
\[
  \{P\in\kbar[Z_1,\dots,Z_n]:\deg P\le d,\ P(\per_w(g))=0\}
\]
together with matrices $H$ over $\kbar[t]$ and $D$ with $HB_W=D\,\tau(H)$
and $H\,z_d(g)=0$ and, for each basis element $P$, a row $\lambda$ with
$P=\lambda H(\theta)\,z_d(Z)$, so that $P(\per_w(g))$ is the value of the symbol in the formal relation
$[W,\lambda H(\theta),z_d(g)]=0$ of Lemma~\ref{lem:formal-relation}, where $W=\bigoplus_{j\le d}V_g^{\otimes j}$.
\end{theorem}

\begin{proof}
Apply Theorem~\ref{thm:support} to $z=z_d(g)$, a Betti vector of $W$, with an
approximation obtained from those of $g$, and compute $P\in\GL_N(\kbar[t])$
whose first columns are a basis of $U_z\cap\kbar[t]^N$; let $H$ be the last rows
of $P^{-1}$ and $D=B_Q$ as in Lemma~\ref{lem:subobject}.  The rows of $H$ span
the annihilator of $U_z$ over $E$, and since $P^{-1}(\theta)$ is invertible
they span the saturated lattice $\{\ell\in\cO_0^{1\times N}:\ell z=0\}$.  By
Proposition~\ref{prop:structure}(6) the rows of $H(\theta)$ span the linear
relations among the images of the entries of $z_d(Z)$ in $R(g)$, and by
Theorem~\ref{thm:algebraic} these are all the linear relations among the
entries of $z_d(\per_w(g))$.  Every $P$ of degree at most $d$ is
$\rho\,z_d(Z)$ for some $\rho\in\kbar^{1\times N}$, and $P(\per_w(g))=0$ exactly
when $\rho$ is in the row space of $H(\theta)$; a basis of the image of this
row space is the output, each element $P=\rho\,z_d(Z)$ with a row $\lambda$
over $\kbar$ such that $\rho=\lambda H(\theta)$, found by linear algebra
over $\kbar$.  Since $\lambda H$ has entries in $\kbar[t]\subseteq\cO_0$ and
$\lambda Hz=0$, Lemma~\ref{lem:formal-relation} gives
$[W,\lambda H(\theta),z]=0$, and the value of this symbol is
$\lambda H(\theta)z_d(\per_w(g))=P(\per_w(g))$.  The identity $Hz=0$ is certified by
Lemma~\ref{lem:zero-test}.
\end{proof}

The algorithm computes all relations up to each prescribed degree; it gives
no bound on the degrees of generators of the whole ideal of relations, and no
complexity bound is claimed.

\section*{Declaration of generative AI assistance}

The author used Claude (Anthropic) and ChatGPT/Codex (OpenAI) as research and
software-assistance tools for exploratory mathematics, manuscript
organization, citation checking and language editing.  The author reviewed
and approved the final manuscript and accepts full responsibility for its
contents.


\begin{thebibliography}{CWY25}

\bibitem[ABP04]{ABP04}
G.~W. Anderson, W.~D. Brownawell and M.~A. Papanikolas,
\newblock Determination of the algebraic relations among special
$\Gamma$-values in positive characteristic,
\newblock \emph{Ann. of Math. (2)} \textbf{160} (2004), no.~1, 237--313.

\bibitem[AM69]{AM69}
M.~F. Atiyah and I.~G. Macdonald,
\newblock \emph{Introduction to Commutative Algebra},
\newblock Addison-Wesley, Reading, MA, 1969.

\bibitem[And04]{And04}
Y.~Andr\'e,
\newblock \emph{Une introduction aux motifs (motifs purs, motifs mixtes,
p\'eriodes)},
\newblock Panoramas et Synth\`eses \textbf{17}, Soci\'et\'e Math\'ematique de
France, Paris, 2004.

\bibitem[Ayo14]{Ayo14}
J.~Ayoub,
\newblock Periods and the conjectures of Grothendieck and Kontsevich--Zagier,
\newblock \emph{Eur. Math. Soc. Newsl.} \textbf{91} (2014), 12--18.

\bibitem[Ayo15]{Ayo15}
J.~Ayoub,
\newblock Une version relative de la conjecture des p\'eriodes de
Kontsevich--Zagier,
\newblock \emph{Ann. of Math. (2)} \textbf{181} (2015), no.~3, 905--992.

\bibitem[Bak26]{FGT}
D.~C. Baker,
\newblock Frobenius Genericity and Transcendence without Heights in
Positive Characteristic,
\newblock Version~2, Zenodo, December 21, 2026,
\href{https://doi.org/10.5281/zenodo.25430016}{doi:10.5281/zenodo.25430016}.

\bibitem[BGR84]{BGR84}
S.~Bosch, U.~G\"untzer and R.~Remmert,
\newblock \emph{Non-Archimedean Analysis},
\newblock Grundlehren der mathematischen Wissenschaften \textbf{261},
Springer, Berlin, 1984.

\bibitem[Che25]{Che23}
Y.-T. Chen,
\newblock A $v$-adic variant of Anderson--Brownawell--Papanikolas linear
independence criterion and its application,
\newblock \emph{Math. Res. Lett.} \textbf{32} (2025), no.~4, 1085--1120;
arXiv:2308.05825v1, whose theorem numbers we cite.

\bibitem[CHN26]{CHN26}
Y.-T. Chen, W.-C. Huang and C. Namoijam,
\newblock Linear equations on $t$-modules,
\newblock preprint, 2026, arXiv:\allowbreak 2606.29688v1.

\bibitem[Con99]{Con99}
B.~Conrad,
\newblock Irreducible components of rigid spaces,
\newblock \emph{Ann. Inst. Fourier (Grenoble)} \textbf{49} (1999), no.~2,
473--541.

\bibitem[CP12]{CP12}
C.-Y. Chang and M.~A. Papanikolas,
\newblock Algebraic independence of periods and logarithms of Drinfeld
modules, with an appendix by B.~Conrad,
\newblock \emph{J. Amer. Math. Soc.} \textbf{25} (2012), no.~1, 123--150.

\bibitem[CPY11]{CPY}
C.-Y. Chang, M.~A. Papanikolas and J.~Yu,
\newblock Frobenius difference equations and algebraic independence of zeta
values in positive equal characteristic,
\newblock \emph{Algebra Number Theory} \textbf{5} (2011), no.~1, 111--129.

\bibitem[CPY19]{CPY19}
C.-Y. Chang, M.~A. Papanikolas and J. Yu,
\newblock An effective criterion for Eulerian multizeta values in positive
characteristic,
\newblock \emph{J. Eur. Math. Soc.} \textbf{21} (2019), no.~2, 405--440;
arXiv:1411.0124v2, whose numbering we cite.

\bibitem[CWY25]{CWY25}
C.-Y. Chang, F.-T. Wei and J. Yu,
\newblock $v$-adic periods of Carlitz motives and Chowla--Selberg formula
revisited,
\newblock preprint, 2025, arXiv:2407.15024v3, whose numbering we cite.

\bibitem[EGA4]{EGA4}
A.~Grothendieck,
\newblock \'El\'ements de g\'eom\'etrie alg\'ebrique. IV. \'Etude locale des
sch\'emas et des morphismes de sch\'emas, troisi\`eme partie,
\newblock \emph{Publ. Math. Inst. Hautes \'Etudes Sci.} \textbf{28} (1966).

\bibitem[Eis95]{Eis95}
D.~Eisenbud,
\newblock \emph{Commutative Algebra with a View Toward Algebraic Geometry},
\newblock Graduate Texts in Mathematics \textbf{150}, Springer, New York,
1995.

\bibitem[GG26]{GG26}
O.~Gezmi\c{s} and N.~Green,
\newblock Mellin transform formulas for special values of Goss
$L$-functions,
\newblock preprint, 2026, arXiv:2611.09821.

\bibitem[Har77]{Har77}
R.~Hartshorne,
\newblock \emph{Algebraic Geometry},
\newblock Graduate Texts in Mathematics \textbf{52}, Springer, New York, 1977.

\bibitem[HJ20]{HJ20}
U.~Hartl and A.-K. Juschka,
\newblock Pink's theory of Hodge structures and the Hodge conjecture over
function fields,
\newblock in \emph{$t$-Motives: Hodge Structures, Transcendence and Other
Motivic Aspects}, EMS Series of Congress Reports, European Mathematical
Society, Z\"urich, 2020; arXiv:1607.01412.

\bibitem[HMS17]{HMS17}
A.~Huber and S.~M\"uller-Stach,
\newblock \emph{Periods and Nori Motives},
\newblock Ergebnisse der Mathematik und ihrer Grenzgebiete (3) \textbf{65},
Springer, Cham, 2017.

\bibitem[Hub20]{Hub20}
A.~Huber,
\newblock Galois theory of periods,
\newblock \emph{M\"unster J. Math.} \textbf{13} (2020), no.~2, 573--596;
arXiv:1811.06268v1, whose numbering we cite.

\bibitem[KZ01]{KZ01}
M.~Kontsevich and D.~Zagier,
\newblock Periods,
\newblock in \emph{Mathematics Unlimited---2001 and Beyond}, Springer,
Berlin, 2001, pp.~771--808.

\bibitem[Lan02]{Lan02}
S.~Lang,
\newblock \emph{Algebra}, revised third edition,
\newblock Graduate Texts in Mathematics \textbf{211}, Springer, New York, 2002.

\bibitem[Mat80]{Mat80}
H.~Matsumura,
\newblock \emph{Commutative Algebra}, second edition,
\newblock Benjamin/Cummings, Reading, MA, 1980.

\bibitem[Mat26]{Mat26}
D.~Matsuzuki,
\newblock Algebraic independence of $v$-adic Carlitz multiple
polylogarithms via period interpretations,
\newblock preprint, 2026, arXiv:2611.25267.

\bibitem[Mau22]{Mau22}
A.~Maurischat,
\newblock Algebraic independence of the Carlitz period and its
hyperderivatives,
\newblock \emph{J. Number Theory} \textbf{240} (2022), 145--162;
arXiv:2104.02630.

\bibitem[Mis12]{Mis12}
Y.~Mishiba,
\newblock On $v$-adic periods of $t$-motives,
\newblock \emph{J. Number Theory} \textbf{132} (2012), no.~10, 2132--2165;
arXiv:1105.6243v1, whose numbering we cite.

\bibitem[Nam25]{Nam25}
C.~Namoijam,
\newblock Algebraic relations among hyperderivatives of periods and
logarithms of Drinfeld modules,
\newblock \emph{Algebra Number Theory} \textbf{19} (2025), 1259--1311;
arXiv:2103.09485.

\bibitem[Pap08]{Pap08}
M.~A. Papanikolas,
\newblock Tannakian duality for Anderson--Drinfeld motives and algebraic
independence of Carlitz logarithms,
\newblock \emph{Invent. Math.} \textbf{171} (2008), no.~1, 123--174;
arXiv:math/0506078v2, whose theorem numbers we cite.

\bibitem[Stacks]{Stacks}
The Stacks Project Authors,
\newblock \emph{The Stacks Project},
\newblock \href{https://stacks.math.columbia.edu}{https://stacks.math.columbia.edu}, 2026.

\end{thebibliography}
\end{document}